\documentclass[11pt]{article}
\advance\evensidemargin by -1in
\advance\oddsidemargin by -1in
\usepackage{amssymb}
\usepackage{amsmath}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[round]{natbib}
\bibpunct{(}{)}{;}{a}{}{,}
\usepackage[colorlinks=true,urlcolor=green,linkcolor=blue,citecolor=blue,bookmarksdepth=subsection,plainpages=false]{hyperref}

\hypersetup{
  pdftitle={Foundations built on two urelements},
  pdfauthor={Andr\'as Kornai},
  pdfsubject={Foundations; theory of concatenation; relative interpretation},
  pdfkeywords={urelements, strings, concatenation, prefix codes, interpretation, holors, semirings, contraction, tensor networks, Isabelle, Lean},
  pdfinfo={Acknowledgment={Text, proofs and formal developments prepared with Claude (Anthropic), models Claude Fable 5 and Claude Fable 5.2; see the section Contributions and acknowledgments.}}
}

\newtheorem{definition}{Definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{exercise}{Exercise}
\theoremstyle{definition}
\newtheorem{example}{Example}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\by}[1]{\texttt{#1}}

\newcommand{\Bg}{\mathrm{B}}
\newcommand{\En}{\mathrm{E}}
\newcommand{\Pt}{\mathrm{P}}
\newcommand{\Rc}{\mathrm{R}}

\title{Foundations built on two urelements}
\author{Andr\'as Kornai}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
\noindent In this paper we are building a foundational theory with the
goal of carrying both commonsensical and mathematical reasoning about
existence. We grant the existence of two urelements and a concatenation
rule so that strings can be formed. No sets are granted. A table is an
arrangement of strings that is written out in full, and we show that the
rows of a table, if none is a beginning of another, may be used as new
urelements without loss of generality; so the bytes, or any alphabet
that is convenient, are at our disposal. From strings and tables we
build holors (in the sense of Lean), the rectangular arrangements of
entries that take the place of tensors. As long as their indices and
values are rows of small tables, a scale of seven values being the main
example, no arithmetic is needed, neither Peano's nor Robinson's.
Numbers come late. From a schema of induction over strings we derive
Peano's axioms for the successor of the numerals written in base two;
that the theory of strings has the strength of first-order Peano
arithmetic is known, and we say what
must be grafted on to guarantee that all numbers are standard. Integers,
rationals and reals follow, and an infinite number is adjoined as an
ideal element. Relations, functions, monoids and categories are had as
tables or as formulas with proofs, and regular expressions, automata and
transducers are defined on this footing. We define the contraction of holors, networks of holors
with their size and volume, and block structure, and we compute the
gain in description length in two examples. Derived from the axioms by
machine, in first-order logic, are the statement that the rows of a
table satisfy the axioms of strings, Peano's axioms for the successor,
and the recursions for automata and transducers. The transfer of
theorems from a larger alphabet and the theorem on ideal elements are
proved by machine as theorems about derivations, and their application
to the derived statements is argued in the text. The equivalence of
structures is proved by machine for words of finitely many letters. We
say of every other statement how far it has been checked.
\end{abstract}

\tableofcontents

\section{What exists}\label{intro}

We begin with a linguistic sketch of ontology. This is a considerably
simpler task than actual ontology, in that \emph{every meaningful
linguistic expression is automatically assumed to exist}, at least in
the mind of the speaker and/or hearer. By `meaningful' we simply mean
that the hearer can assign meaning to it (can form an idea) rather than
some stricter notion such as `being free of contradictions' or `being
compatible with physical reality'. Other, yet more strict notions of
existence, such as `neither directly containing nor implying a
contradiction' or `being directly observable' are also possible, and we
will have occasion to talk about these as well, but we note that much
of ontological flavor and commitment is directly tied to linguistic
type.

Existence of proper nouns or `named entities' can be demonstrated by
ostension: \emph{look, here is this thing, we call it the Eiffel
Tower}. This also works well for sublunary material substances, natural
kinds in particular, \emph{this animal we call the giraffe}, and in
general for all kinds of nouns, continuous or discrete, liquid or
solid. With gaseous materials this is considerably harder, it takes a
lot of instrumentation, and building up faith in the reliability of the
instruments, to demonstrate e.g.\ the existence of helium.

With adjectives, this is a bit harder, but belief in the existence of
qualia is not hard to muster. The idea that black and white exist, or
what is the same, there are things enjoying the property of blackness
or whiteness, has a lot to recommend it. Ostension remains a key
learning mechanism, as we can point at such things, and teach qualia by
means of examples. To a limited extent the same is true of verbs: the
complex muscular actions and noisemaking involved in sneezing are much
easier to teach by example than by providing some analytic description.
The existence of abstract relational properties as expressed by
prepositions and syncategoremata requires more work. Are there really
things like \emph{under} in the real world?\footnote{We claim there
are, and invite the reader to form their own opinion before consulting
Ch.~3 of \citet{Kornai:2022}.}

In the world of ideas, direct ostension is still feasible: to prove
that not every finite group is cyclic it is sufficient to point at the
Klein group, as given by its multiplication table. One still needs to
check that the group axioms hold, but this can be done reasonably fast.
The reader will know where we are going with this: the alternating
group $A_{64}$ can no longer be presented by a multiplication table,
since that would require a table with about $10^{177}$ entries, whereas
the information content of the entire universe is below $10^{120}$.
That we have no doubt about the existence of $A_{64}$ is due to our
trust in indirect methods, such as provided by Cayley's theorem.

Altogether, the primary means of ascertaining existence is ostension,
direct sensory mapping to concepts denoted by linguistic expressions.
Indirect mapping, mediated by instruments, is just as good, as long as
we trust the chain of instruments involved. Cultural transmission
through other observers would also be possible, and indeed we rely on
this method quite often (this author has never seen a duckbill platypus
with his own eyes but is reasonably certain such animals exist), but we
ignore it here since in the case that motivates this work it obviously
fails: the priests may tell you God exists but if you are agnostic such
assurances are manifestly insufficient to convince you. You want proof,
and it better be good.

In the analysis pursued here, indirect proofs transfer existence from
objects you already know to exist by methods you absolutely trust. In
most of mathematics, the ontology is furnished by sets: you believe
them to exist, there are things out there that satisfy the usual
axioms. Once you do, you can build up other objects of interest,
numbers in particular, by repeated applications of operations whose
success is axiomatically guaranteed. Here we build from less: we ask
for belief in the existence of two \emph{urelements} 0 and 1, and build
linguistic objects (strings, tables, higher tensors) from these.
Numbers actually come rather late. Measures, probabilities, and notions
such as \emph{almost everywhere}, which the analysis of positive
properties in a continuation of this work will need, are not reached in
this paper.

\subsection*{The picture}

Everything in this paper is a string of two letters. What a string is
taken for is said by a second string, its \emph{shape}, which says
where the first is to be cut. A string of entries cut once is a row of
them. Cut at two levels it is a table, a row of rows, and cut at $k$
levels it is a rectangular arrangement of $k$ dimensions. Such
arrangements are holors (in the sense of Lean, Section \ref{holors}).
The word is used here in place of ``tensor'', which promises a
multilinear algebra that is not assumed. The entries of a holor may be
holors, with the urelements at the bottom.

The levels are counted by the numbers. There is no level beyond these,
and no induction along the ordinals. A level belongs to a string
together with its shape and not to the string alone: over the two
letters, $0110$ is a row of four entries and also a table of two rows.
The dimensions of a holor may be grouped, which changes the shape, and
they may be permuted, which changes the string. Which of these
presentations are to count as one object is left open in this paper,
and Section \ref{tensors} states it as a direction of research. Everything here is countable, and what is
actually constructed is as a rule explicitly finite, in the sense of
carrying an explicit bound on its size \citep{Kornai:2003b}. No set
theory is presupposed. The aim of the construction is a foundation that
carries core mathematics: everything short of set theory itself, and
certainly enough for the classical mathematics of physics and
engineering. This paper does not reach the aim, and Section \ref{reals}
says what is missing for analysis.

It would be convenient to grant $256$ urelements, the bytes. With so
many letters a bracket, a comma, a digit or a mark of type can each be
one letter, and an ordered pair is written down instead of being coded.
But what is granted should be as little as possible. A single letter
yields only the tallies, whose concatenation is addition, and these are
all that predicative arithmetic uses \citep{Nelson:1986}; the work
becomes a great deal lighter when numbers are written in base two, or
in any base up to the number of letters granted. Theorem
\ref{thm:adjoin} removes the conflict. Two urelements
are granted; the bytes are constructed, as the rows of a table; and the
rows of such a table can be used as urelements with nothing lost. The
table must be one that is written out. One example shows what the
theorem has to take care of. Let the rows be $00$, $01$, $10$, $11$,
four new letters. The string $0110$ is the second letter followed by
the third. It may be cut in the middle and nowhere else: the $11$ that
stands across the cut is not an occurrence of the fourth letter. The
strings formed from rows, and the places where they may be cut, have to
be picked out by a formula of the language of two letters, and
induction over them has to be derived; Sections \ref{tables} and
\ref{adjunction} do this. The numbers that appear below
before Section \ref{nat}, such as $2$, $16$, $256$, count things on the
page and play no part in the proofs.

\subsection*{What depends on what}

The construction has four stages. Each uses more than the one before,
and the paper says of each statement at which stage it stands.

\begin{center}
\small
\begin{tabular}{@{}p{0.16\textwidth}p{0.34\textwidth}p{0.42\textwidth}@{}}
\toprule
stage & what is used & what is had\\
\midrule
I. things written out & the two letters, concatenation, (S1) to (S3),
and the comparison of strings that are on the page & any particular
table; a particular holor whose indices and values are rows of tables;
its contractions; the value of a particular network. No number occurs
(Section \ref{holors})\\[3pt]
II. rules & the schema (S4), induction over strings & statements about
every string and every table, among them the adjunction of alphabets
(Sections \ref{strings} to \ref{bytes}); whatever is given by a rule:
the numerals and their arithmetic, the integers, the rationals, the
reals (Sections \ref{nat} to \ref{reals})\\[3pt]
III. standard numbers & (S4) for all properties, and not for formulas
only & that there are no numbers other than the numerals (Section
\ref{nat})\\[3pt]
IV. an infinite number & a new constant with its axioms, in the place
of III & infinitesimals (Section \ref{nonstd})\\
\bottomrule
\end{tabular}
\end{center}

\subsection*{The decisions}

The following decisions shape the construction. Each is stated here
and taken up in the section named.

\begin{enumerate}
\item \emph{Two urelements are granted, and no sets.} Larger alphabets
are constructed, and Theorem \ref{thm:adjoin} says that nothing is lost
by using them (Sections \ref{adjunction} and \ref{bytes}).
\item \emph{A table is written out, and a rule is a formula.} What is
written out in full may be adjoined as letters. What ends in ``and so
on'' is given by a rule and is constructed among the strings; the
numerals are of this kind (Remark ``where the theorem stops'').
\item \emph{The small index structures need no arithmetic.} The indices
of a holor are the rows of a table, and the step from an index to the
next is a table as well, with one line fewer than there are indices.
Neither Peano's axioms nor Robinson's are called on, and there is no
index before the first or after the last. A circular step is another
table, to be chosen where it is wanted and not assumed everywhere
(Section \ref{holors}).
\item \emph{The values need a sum and a product.} The entries of a
holor are never divided and seldom subtracted, so the values are asked
to form a commutative semiring, given by two tables. The truth values
are one instance and a chain of a few values, seven in the case of most
use, is another. That every value have a negative is a further
assumption, and the paper says where it is made: for the integers, and
for the blocks of the complex numbers. A chain has a subtraction
without it, a partial one, which is kept apart from its sum (Sections
\ref{holors} and \ref{tensors}).
\item \emph{There is no general notion of function.} A function is a
table, or a formula with a proof that it gives one value. A monoid or a
category is a few domains and functions with proofs of its equations.
A statement about every function is a schema (Section \ref{rel}).
\item \emph{Numbers come with stage II and not before.} With (S4) the
theory of strings interprets first-order Peano arithmetic and is
interpreted in it \citep[Section 1]{Ganea:2009}. So the numbers of this
paper are not a weak fragment. The schema is taken in full, and no
weaker schema has been tried (Sections \ref{strings} and \ref{nat}).
\item \emph{The standard numbers are a graft.} No axioms of first order
that hold of the numerals exclude a number greater than all of them. It
is excluded by (S4) read for all properties. This reading is of second
order, and it is the one that the proof assistants make when strings
are declared as a type with induction. The paper uses it in the files
named in Section \ref{check} and nowhere else; the derivations in
Isabelle/FOL use the schema (Section \ref{nat}).
\item \emph{A number has one name where that can be had.} Integers and
rationals are strings in canonical form. A real is a rule, the reals
are countable, and a real has many names (Sections \ref{intrat} and
\ref{reals}).
\item \emph{The infinite number is adjoined by axioms.} No model is
taken and no ultrafilter is chosen, and so some questions about the
infinite number are left undecided (Section \ref{nonstd}).
\item \emph{The library of Lean is a model, and it is used in one
direction.} The lists of the two letters in Lean satisfy the axioms.
Hence what is proved here is true of them, and the constructions can be
compared there with the declarations of the library Mathlib. A theorem
of the library about lists is not a theorem of this paper until it is
derived from the axioms; the library rests on functions, quotients and
the axiom of choice, none of which is granted here. Proposition
\ref{prop:peano} is derived from the axioms, and it is proved a second
time in the model, by induction over lists and without numbers, which
is audited (Sections \ref{nat} and \ref{check}).
\end{enumerate}

\subsection*{The plan}

Sections \ref{strings} to \ref{bytes} have the axioms, the tables and
the central theorem, with the bytes as its first use. Section
\ref{use} writes marks, pairs and sorts in bytes. Section
\ref{holors} has holors at stage I, and Section \ref{rel} relations,
functions, monoids, categories, regular expressions, automata and
transducers. Sections \ref{nat} to \ref{reals} have the numbers,
Section \ref{nonstd} the infinite number, and Section \ref{tensors}
blocks, networks and their volume. Section \ref{future} lists what is
left for later work, and Section \ref{check} says what the machines
checked.

Sections \ref{strings} to \ref{bytes} are the part that has been
checked by machine from the axioms. They come first because the later
sections write their strings in bytes. A reader who wants the picture
before the proofs may read the definitions of Sections \ref{strings}
and \ref{tables}, the statement of Theorem \ref{thm:adjoin}, and go on
to Section \ref{holors}.

\section{Strings}\label{strings}

\begin{definition}[strings]\label{def:strings}
There are two \emph{letters}, $0$ and $1$, and an operation of
\emph{concatenation} forming $xy$ from $x$ and $y$. The \emph{strings}
are the letters and what concatenation forms from strings. The axioms
are
\begin{enumerate}
\item[(S1)] $(xy)z=x(yz)$;
\item[(S2)] $0\neq1$, and neither $0$ nor $1$ is of the form $xy$;
\item[(S3)] if $xy=uv$ then $x=u$ and $y=v$, or $x=uw$ and $wy=v$ for
some $w$, or $xw=u$ and $y=wv$ for some $w$;
\item[(S4)] a property that holds of $0$ and of $1$, and of $x0$ and
$x1$ whenever it holds of $x$, holds of every string.
\end{enumerate}
A \emph{property} in (S4) is a formula of the language whose only
primitives are the two letters, concatenation and equality. There is no
empty string; Exercise \ref{ex:empty} will adjoin one.
\end{definition}

(S1) to (S3) are the theory of concatenation of
\citet{Grzegorczyk:2005}, axiom for axiom: associativity and (S3), both
of which he credits to Tarski, and three axioms which say that the two
letters are indivisible and different. \citet{Grzegorczyk:2008} call
(S3) the editor axiom. Two
editors divide one book into two volumes; either they divide it alike,
or their divisions differ by a part that one of them puts at the end of
the first volume and the other at the beginning of the second. The axioms
go back to Tarski's paper on the concept of truth
\citep[pp.~173--174]{Tarski:1956}, where the theory of expressions is
axiomatized, as far as he knew for the first time. His alphabet is
infinite. His Axioms 1 to 3 say of his signs what (S2) says of $0$ and
$1$. His Axiom 4 is (S3), stated as an equivalence, and the half that
is not in (S3) is equivalent to (S1), as \citet[Section 1.4]{Visser:2009}
notes. His Axiom 5 is induction, over classes of
expressions, with the step from $x$ and $y$ to $xy$.
\citet{Quine:1946} states no axioms. He shows
that arithmetic can be defined from concatenation as soon as there are
two atoms, and he does without an empty sequence, as Grzegorczyk does
and as is done here. The same axioms are stated for
any alphabet that is written out: (S2) then says that the letters
differ from one another and that none is of the form $xy$, and (S4) has
a clause $xa$ for each letter $a$.

A string is not an ordered set of instances of letters. Order, set and
instance are notions none of which are available at this stage, and
none is needed.
The urelements equal only themselves, by (S2). The string $00$ is not
two things in a row; it is one string, of which the letter $0$ is both
a beginning and an end. Order is derived: $x$ is a \emph{beginning} of
$z$ if $z=x$ or $z=xy$ for some $y$, and an \emph{end} of $z$ if $z=x$
or $z=yx$.

\begin{lemma}\label{lem:strings}
\begin{enumerate}
\item If $xy=xz$ then $y=z$, and if $yx=zx$ then $y=z$.
\item No string $x$ is of the form $xy$.
\item If $x$ and $u$ are beginnings of one string, one of them is a
beginning of the other.
\item A property that holds of $z$ whenever it holds of every beginning
of $z$ other than $z$ holds of every string.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) By (S4) on $x$. If $x$ is a letter $a$ and $ay=az$, then by (S3)
$y=z$, or $a=aw$, or $aw=a$, and the last two are excluded by (S2). If
$x=x'a$ and $x'(ay)=x'(az)$, then $ay=az$ by the hypothesis on $x'$,
and $y=z$ by the case of a letter. On the other side, if $ya=za$ then
by (S3) $y=z$, or $wa=a$, or $a=wa$ for some $w$, the last two excluded
by (S2); and if $(yx')a=(zx')a$ then $yx'=zx'$, whence $y=z$ by the
hypothesis on $x'$. (2) By (S4) on $x$: $a=ay$ is excluded by (S2), and
$x'a=x'ay$ gives $a=ay$ by (1). (3) is (S3): if $xy=uv$ then $x=u$, or
$x=uw$, or $xw=u$; and if one of $x$, $u$ is the string itself there is
nothing to prove. (4) Let $\varphi$ be such a property and apply (S4)
to the property that $\varphi$ holds of every beginning of $z$. A
letter has no beginning other than itself, by (S2), so $\varphi$ holds
of it. If $u$ is a beginning of $za$ other than $za$, then $za=uv$, and
by (S3) $u=z$, or $z=uw$, or $a=wv$ for some $w$, the last excluded by
(S2); so $u$ is a beginning of $z$. Hence if $\varphi$ holds of every
beginning of $z$ it holds of every beginning of $za$ other than $za$,
and so of $za$.
\end{proof}

Definitions by recursion on the beginnings of a string will be used.
Each abbreviates a formula of the language of Definition
\ref{def:strings} which speaks of a string recording the earlier stages
of the recursion. The device is Quine's. In \citet[footnote
2]{Quine:1936} a finite class or relation of strings is written as one
string, in which the members are set off by a separator: one letter
followed by a run of the other as long as all the members together.
\citet{Quine:1946} defines the product and the power of arithmetic by
a like device. Quine argues from the meaning of the notation,
and no axioms are in play. Here one recursion is used, the definition of
the strings formed from the rows of a table; its formula is written out
in Section \ref{tables}, and what is needed of it is derived from (S1)
to (S4).

Without (S4) the theory does not prove the cancellation of Lemma
\ref{lem:strings}(1), as \citet[p.~169]{Grzegorczyk:2005} notes, but it
already interprets Robinson's arithmetic and is interpreted in it
\citep{Ganea:2009,Visser:2009,Svejdar:2009}. With
(S4) it is, in other
axioms, the first-order theory of strings with induction of
\citet[Section 1]{Ganea:2009}, which interprets first-order Peano
arithmetic and is interpreted in it; Ganea calls the result probably
folklore.

Ideal elements will be used time and again in the continuation of this
work, and the first candidate is at hand.

\begin{exercise}[the empty string]\label{ex:empty}
Extend the calculus (S1) to (S4) by an ideal element in the sense of
\citet{Hilbert:1926}, the \emph{empty string} $\varepsilon$, so that
the extension is consistent, proves nothing about the strings
different from $\varepsilon$ that the old calculus does not prove, and
makes $\varepsilon$ an existing and unique object, named independently
of the size of the alphabet, as $0$ is the same zero in every ring.
\end{exercise}

A solution is given in Appendix A, at the end of the paper, so that
the reader may try first. Section \ref{check} says how far it has been
checked by machine.

\section{Tables}\label{tables}

The strings formed from the rows of a table are to be the rows
themselves and the strings $xt$ with $x$ so formed and $t$ a row. This
is a recursion, and the definition that follows turns it into a
formula. A string $x$ is a \emph{part} of $z$ if $z$ is $x$, or $ux$,
or $xv$, or $uxv$, for some $u$ and $v$. Write $\Bg(x,z)$,
$\En(x,z)$ and $\Pt(x,z)$ for the formulas that say that $x$ is a
beginning, an end, a part of $z$.

\begin{definition}[tables]\label{def:table}
A \emph{table} is an arrangement of strings, its \emph{rows}, written
out in full: every row is on the page, no string is written twice, and
nothing is left to an ``and so on''. A table is \emph{prefix-free} if
no row is a beginning of another row. For a table $T$ write $T(y)$ for
the formula that says that $y$ is a row: the disjunction of the
equations $y=t$, one for each row $t$.

A string $w$ is a \emph{record} of $z$ with \emph{frame} $f$ if
\begin{enumerate}
\item[(R1)] $f$ is not a part of $z$;
\item[(R2)] $w$ ends in $fzf$;
\item[(R3)] whenever a beginning of $w$ is $fyf$, with $f$ not a part
of $y$, then $y$ is a row;
\item[(R4)] whenever a beginning of $w$ is $ufyf$, with $f$ not a part
of $y$, there are a string $x$ and a row $t$ such that $f$ is not a
part of $x$, $y=xt$, and $u$ ends in $fx$.
\end{enumerate}
A string $z$ is a \emph{$T$-string} if it has a record with some frame.
In symbols, $\Rc_T(w,f,z)$ is the formula
\begin{multline*}
\neg\Pt(f,z)\;\wedge\;\En(fzf,w)\;\wedge\;
\forall b\,\forall y\,\Bigl[\Bg(b,w)\wedge\neg\Pt(f,y)\;\rightarrow\;
\bigl(b=fyf\rightarrow T(y)\bigr)\;\wedge\\
\forall u\,\bigl(b=ufyf\rightarrow
\exists x\,\exists t\,(\neg\Pt(f,x)\wedge T(t)\wedge y=xt\wedge
\En(fx,u))\bigr)\Bigr],
\end{multline*}
and $z$ is a $T$-string if $\exists f\,\exists w\,\Rc_T(w,f,z)$.
\end{definition}

A record lists, between frames, the $T$-strings met on the way to $z$:
a row, that row followed by a row, and so on up to $z$, each entry
being the one before it followed by a row. The formula uses
concatenation, equality and $T$, and the letters $0$ and $1$ do not
occur in it. A frame serves if it cannot turn up in a record where it
was not put. Call $f$ \emph{unbordered} if no beginning of $f$ other
than $f$ is an end of $f$; two occurrences of an unbordered string
cannot overlap.

\begin{proposition}[frames]\label{prop:frames}
\begin{enumerate}
\item No string $x$ is of the form $yx$ or $yxv$.
\item If $f$ is unbordered and $b$ and $bk$ both end in $f$, then $f$
is a part of $k$.
\item Let $f$ be unbordered, let $w$ and $b$ end in $f$, and let $f$ be
a part neither of $y$ nor of $y'$. If $ws=byf$ for a beginning $s$ of
$y'f$, then $y=y'$ and $w=b$.
\item For every string $z$ there is an unbordered string that is not a
part of $z$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) By (S4) on $x$, as for Lemma \ref{lem:strings}(2). A letter is of
neither form, by (S2). If $x'a=yx'a$ then $x'=yx'$ by Lemma
\ref{lem:strings}(1). If $x'a=(yx')(av)$ then by (S3) $a=av$, or
$x'=yx'w$ for some $w$, or $a=w(av)$ for some $w$; the first and the
last are excluded by (S2), the second by the hypothesis on $x'$.

(2) If $bk=f$ then $f$ is $fk$ or $vfk$, against Lemma
\ref{lem:strings}(2) and (1). So $bk=vf$ for some $v$. By (S3) either
$k$ is $f$ or ends in $f$, and then $f$ is a part of $k$; or $b=vj$ and
$jk=f$ for some $j$. In this last case $j$ is a beginning of $f$ other
than $f$. Now $b$ ends in $f$. If $b=f$ then $j$ is an end of $f$. If
$b=v'f$ then $v'f=vj$, and by (S3) $j=f$, or $j$ ends in $f$, or $j$ is
an end of $f$; the first two make $f$ a proper part of itself, since
$f=jk$. So $j$ is an end of $f$ in every case, against the assumption
on $f$.

(3) Apply (S3) to $ws=(by)f$. First case: $w=by$ and $s=f$. Then $f$
is a beginning of $y'f$, so that $y'f=fr$ for some $r$, the equation
$y'f=f$ being excluded by (1). By (S3) $y'$ is $f$ or begins with $f$,
which the assumption on $y'$ excludes, or $y'k=f$ and $f=kr$ for some
$k$, and $k$ is an end of $f$ and a beginning of it other than $f$.
Second case: $w=byk$ and $ks=f$ for some $k$. Here $k$ is a beginning
of $f$ other than $f$, and since $w$ ends in $f$ the argument of (2)
makes $k$ an end of $f$, or $f$ a proper part of itself. Third case: $wk=by$ and $s=kf$ for some $k$.
As $s$ is a beginning of $y'f$, either $y'f=kf$ or $y'f=kfr$ for some
$r$. In the latter, (S3) makes $f$ a part of $y'$, or gives $j$ with
$y'j=kf$ and $f=jr$, so that $j$ is a beginning of $f$ other than $f$;
and a second application, to $y'j=kf$, makes $j$ an end of $f$ or $f$ a
proper part of itself. So $y'f=kf$, whence $k=y'$
by Lemma \ref{lem:strings}(1), and $wy'=by$. By (S3) once more, $w=b$
and $y'=y$, or $w=bk'$ and $y=k'y'$ for some $k'$, or $b=wk'$ and
$y'=k'y$ for some $k'$. In the last two cases $f$ is a part of $k'$ by
(2), and so of $y$ or of $y'$.

(4) Call $m$ a \emph{run of ones} if $0$ is not a part of $m$. By (S4)
on $z$ there is a run of ones that is not a part of $z$: the string
$11$ is a part of neither letter, and if $m$ is not a part of $z$ then
$m1$ is a part neither of $z0$ nor of $z1$. Let $m$ be such a run and
$f=0m$. A beginning of $f$ begins with $0$, and an end of $f$ other
than $f$ is an end of $m$, of which $0$ is not a part; so $f$ is
unbordered. And $f$ is not a part of $z$, since $m$ is a part of $f$.
\end{proof}

\begin{proposition}[the clause]\label{prop:clause}
Let $T$ be a table.
\begin{enumerate}
\item A string $z$ is a $T$-string if and only if $z$ is a row, or
$z=xt$ with $x$ a $T$-string and $t$ a row.
\item A property that holds of exactly the rows and the strings $xt$,
with $x$ having the property and $t$ a row, holds of exactly the
$T$-strings.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) From left to right the record is read off. Let $w$ be a record of
$z$ with frame $f$. If $w=fzf$ then $z$ is a row by (R3). If $w=ufzf$
then (R4) gives $x$ and a row $t$ with $z=xt$, $f$ not a part of $x$,
and $u$ ending in $fx$. The string $uf$ ends in $fxf$, and its
beginnings are beginnings of $w$; so $uf$ is a record of $x$ with frame
$f$, and $x$ is a $T$-string.

From right to left a record is lengthened, and for this the frame must
be unbordered. Let $f$ be unbordered. (a) If $t$ is a row of which $f$
is not a part, then $ftf$ is a record of $t$: by Proposition
\ref{prop:frames}(1) and (3) a beginning of $ftf$ that is $fyf$ or $ufyf$, with
$f$ not a part of $y$, is $ftf$ itself with $y=t$, and the second form
does not occur. (b) If $w$ is a record of $x$ with frame $f$, $t$ is a
row, and $f$ is not a part of $xt$, then $w(xt)f$ is a record of $xt$.
It ends in $f(xt)f$, because $w$ ends in $f$. And a beginning of
$w(xt)f$ is a beginning of $w$, where (R3) and (R4)
hold already, or it is $ws$ with $s$ a beginning of $(xt)f$. If such a
$ws$ is $fyf$ or $ufyf$ with $f$ not a part of $y$, Proposition
\ref{prop:frames}(3) gives $y=xt$ and makes $w$ equal to $f$ or to
$uf$. The first is impossible, since $w$ ends in $fxf$; in the second
$u$ ends in $fx$, and (R4) holds with $x$ and $t$. (c) A $T$-string
has a record with every unbordered frame that is not a part of it. This
is proved by Lemma \ref{lem:strings}(4). Let $z$ be a $T$-string and
$f$ unbordered and not a part of $z$. By what was shown first, $z$ is
a row, and (a) applies, or $z=xt$ with $x$ a $T$-string and $t$ a row.
Then $f$ is not a part of $x$, and $x$ is a beginning of $z$ other than
$z$; so $x$ has a record with frame $f$, and (b) lengthens it. Now let
$z$ be a row, or $xt$ with $x$ a $T$-string and $t$ a row. By
Proposition \ref{prop:frames}(4) there is an unbordered $f$ that is not
a part of $z$, and (a), or (c) and (b), give a record of $z$ with frame
$f$.

(2) By Lemma \ref{lem:strings}(4), applied to the property of $z$
that the given property holds of $z$ if and only if $z$ is a
$T$-string. In $z=xt$ the string $x$ is a beginning of $z$ other than
$z$, and so (1) and what is assumed of the given property turn the one
condition into the other.
\end{proof}

Nothing is assumed of $T$ in Proposition \ref{prop:clause}: the rows
need not be prefix-free, and $T(y)$ may be any formula. The step (c) is
needed because the frame of a record that happens to be given may be a
part of the row that comes next. Quine's separator is the longest run of
one letter in the record; \citet{Visser:2009}, who works without
induction, lets the separators grow along the record; here the frame is
quantified, and (R1) asks of it only that it be no part of $z$.

Whether a table is prefix-free is settled by comparing its rows two at
a time. Since a table is something written out, a statement about every
table is a schema, with one instance for each table; the proofs below
are the same for all. The table with the two rows $0$ and $1$ is
prefix-free by (S2), and its strings are all the strings. The table
with the rows $0$ and $00$ is not, and its second row is formed by
concatenation from its first. Nor is the table with the rows $0$, $01$
and $10$, in which $010$ is formed in two ways, as $0$ before $10$ and
as $01$ before $0$. In neither can the rows be taken for letters.

\begin{lemma}[rows as letters]\label{lem:rows}
Let $T$ be a prefix-free table.
\begin{enumerate}
\item A property that holds of every row, and of $xt$ for every row $t$
whenever it holds of the $T$-string $x$, holds of every $T$-string.
\item If $x$ and $y$ are $T$-strings, so is $xy$.
\item Every $T$-string is a row or is $tx$ with $t$ a row and $x$ a
$T$-string. If $tx=sy$ with $t$ and $s$ rows and $x$ and $y$ any
strings, then $t=s$ and $x=y$; and no row is of the form $tx$ with $t$
a row.
\item No row is of the form $xy$ with $x$ and $y$ $T$-strings.
\item If $u$ and $uw$ are $T$-strings, so is $w$.
\item If $xy=uv$ and all four are $T$-strings, then $x=u$ and $y=v$, or
$x=uw$ and $wy=v$ for some $T$-string $w$, or $xw=u$ and $y=wv$ for
some $T$-string $w$.
\item The table whose rows are the strings $tu$, for $t$ and $u$ rows
of $T$, is prefix-free.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Let $\varphi$ be such a property, and apply Lemma
\ref{lem:strings}(4) to the property of being either no $T$-string or a
$T$-string of which $\varphi$ holds. Let $z$ be a $T$-string. By
Proposition \ref{prop:clause}(1) either it is a row, of which $\varphi$
holds, or $z=xt$ with $x$ a $T$-string and $t$ a row; $x$ is a
beginning of $z$ other than $z$, so $\varphi$ holds of $x$, and
therefore of $xt$.

(2) By (1) on $y$. If $y$ is a row, $xy$ is a $T$-string by Proposition
\ref{prop:clause}(1); and if $xy'$ is a $T$-string so is
$x(y't)=(xy')t$.

(3) The first statement by (1): if $x$ is a row $s$ then $xt=st$, and
if $x=sx'$ then $xt=s(x't)$, where $x't$ is a $T$-string. For the
second, $t$ and $s$ are beginnings of one string, so one is a beginning
of the other by Lemma \ref{lem:strings}(3), and $t=s$ because $T$ is
prefix-free; then $x=y$ by Lemma \ref{lem:strings}(1). For the third,
if a row $s$ were $tx$ then $t$ would be a beginning of $s$, so $t=s$
and $s=sx$, against Lemma \ref{lem:strings}(2).

(4) If a row $r$ were $xy$, then by (3) $x$ is a row $t$ or is $tx'$,
so that $r=ty$ or $r=t(x'y)$, against (3).

(5) By (1) on $u$. Let $u$ be a row $t$ and $tw$ a $T$-string. By (3)
$tw$ is not a row, so $tw=sz$ with $s$ a row and $z$ a $T$-string,
whence $t=s$ and $w=z$. If the statement holds of $u$ and $(ut)w$ is a
$T$-string, then so is $tw$, since $(ut)w=u(tw)$, and so is $w$ by the
case of a row.

(6) By (S3) $x=u$ and $y=v$, or $x=uw$ and $wy=v$, or $xw=u$ and
$y=wv$, for some string $w$; in the second case $u$ and $uw$ are
$T$-strings, in the third $x$ and $xw$, and $w$ is a $T$-string by (5).

(7) Let $tu$ be a beginning of $t'u'$. Then $t'u'$ is $tu$ or $t(uw)$,
so $t=t'$ by (3), and $u'$ is $u$ or $uw$; $u$ is a beginning of $u'$,
and $u=u'$.
\end{proof}

By (3) the first row of a $T$-string and what follows it are
determined, and so is the first row of what follows: a $T$-string is
formed from rows in one way only. The machine check showed the lemma to
hold under less than is stated: (1), (2) and the first statement of (3)
do not use that $T$ is prefix-free; in (4) $y$ may be any string; and
(6) needs only that $x$ and $u$ are $T$-strings.

\section{Adjunction}\label{adjunction}

\begin{definition}[structures]\label{def:structure}
A \emph{signature} is a table of predicate symbols, each with its
places marked. A \emph{structure} built on an alphabet has some of the
strings over the alphabet as its \emph{individuals}, and for a
predicate of the signature and a filling of its places by individuals
it settles at most one of true and false. It is \emph{full} if it
settles every such case and \emph{partial} if it leaves some unsettled.
Two structures for one signature are \emph{strongly equivalent} if
there is a one-to-one correspondence between the individuals of the one
and the individuals of the other, respecting concatenation, under which
every case is settled alike: true to true, false to false, unsettled to
unsettled.
\end{definition}

A structure is whatever settles the cases: a table, a formula, a rule,
or a sequence of tables. Nothing below depends on which. When the
individuals are the closed terms of a language the structure is a
Herbrand structure \citep{Herbrand:1930}.

Structures that satisfy the same sentences might
be called weakly equivalent. Strong equivalence matches them individual
by individual, as grammars that generate the same strings are weakly
equivalent and those that assign them the same structural descriptions
strongly so \citep{Chomsky:1965}. Strongly equivalent structures agree
in whatever depends only on how the cases are settled, under every
scheme of evaluation, two-valued, with gaps, or graded.

The second part of the theorem below is about proofs, and the notion of
proof has to be fixed for it. Formulas are built from equations between
terms by falsity, implication and the universal quantifier, the other
connectives and the existential quantifier being defined from these;
terms are built from variables and letters by concatenation. Proofs are
by natural deduction from assumptions: the rules that introduce and
eliminate implication and the universal quantifier, reductio ad
absurdum, the reflexivity of equality, and the replacement of equals.
A \emph{sentence} is a formula without free variables.

\begin{proposition}[carrying over]\label{prop:carry}
Let $A$ be a set of sentences over one alphabet, which has at least one
letter, and $B$ a set of sentences over another. Let each letter $a$ of the first alphabet be
given a term $r(a)$ over the second in which no variable occurs, and
let $D(x)$ be a formula over the second alphabet with the one free
variable $x$. For a formula $\varphi$ over the first alphabet let
$\varphi^{*}$ be the formula over the second in which each letter $a$
is replaced by $r(a)$ and each quantification $\forall x\,\psi$ by
$\forall x\,(D(x)\rightarrow\psi^{*})$. Suppose that $B$ proves
\begin{enumerate}
\item[(i)] $\alpha^{*}$, for every $\alpha$ in $A$;
\item[(ii)] $D(r(a))$, for every letter $a$;
\item[(iii)] $\forall x\,\forall y\,(D(x)\rightarrow(D(y)\rightarrow
D(xy)))$.
\end{enumerate}
Then for every sentence $\varphi$ that $A$ proves, $B$ proves
$\varphi^{*}$. For a formula $\varphi$ with free variables that $A$
proves, $\varphi^{*}$ is proved from $B$ together with the assumptions
$D(x)$ for the variables $x$ free in $\varphi$.
\end{proposition}
\begin{proof}
By induction on the proof of $\varphi$. What is shown is this: if
$\varphi$ is proved from assumptions $\Gamma$, and $\Delta$ is a set of
formulas over the second alphabet that proves $\gamma^{*}$ for every
$\gamma$ in $\Gamma$, $D(x)$ for every variable $x$, and (ii) and
(iii), then $\Delta$ proves $\varphi^{*}$. The translation commutes
with falsity and implication, and this settles assumption, the rules of
implication and reductio, the new assumption $\gamma$ being matched by
$\gamma^{*}$. Let $\forall x\,\psi$ be introduced, from a proof of
$\psi$ in which $x$ occurs in no assumption. The variables may be
renamed so that $x$ does not occur in $\Delta$ either, and $\Delta$
proves $D$ of every other variable. With $D(x)$ added, $D$ is proved of
every variable again; so $\psi^{*}$ is proved, and without the added
assumption $D(x)\rightarrow\psi^{*}$, hence $(\forall
x\,\psi)^{*}$. Let $\forall x\,\psi$ be eliminated in favour of
$\psi(t)$. From $(\forall x\,\psi)^{*}$ one has $D(t^{*})\rightarrow
\psi^{*}(t^{*})$, and $D(t^{*})$ is proved from $\Delta$ for every
term $t$, by induction on $t$: for a variable by assumption, for a
letter by (ii), for a concatenation by (iii). Since the translation
commutes with substitution, $\psi^{*}(t^{*})$ is $(\psi(t))^{*}$; the
same fact settles the two rules of equality.

Now let $A$ prove $\varphi$, and take for $\Delta$ the sentences of $B$
with $D(x)$ for every variable $x$. Then $\Delta$ proves
$\varphi^{*}$. Put the term $r(a)$ of some letter $a$ for every
variable that is not free in $\varphi$. A proof remains a proof under
substitution; $B$ and $\varphi^{*}$ are unchanged; and the assumptions
$D(x)$ for those variables become $D(r(a))$, which $B$ proves.
\end{proof}

\begin{theorem}[adjunction]\label{thm:adjoin}
Let $T$ be a prefix-free table with at least one row, and let there be
an alphabet with one letter for each row of $T$.
\begin{enumerate}
\item With the rows of $T$ for letters and the $T$-strings for strings,
(S1) to (S4) hold.
\item Whatever is proved from (S1) to (S4) for the alphabet is proved
from (S1) to (S4) for $0$ and $1$, when each letter is replaced by its
row and ``string'' by ``$T$-string''.
\item Let the strings over the alphabet be the \emph{words}, those
written with finitely many letters. Every structure, full or partial,
built on the words is strongly equivalent to a structure built on $0$
and $1$, under the correspondence that replaces each letter by its
row.
\end{enumerate}
The rows of a table that is written out in full may therefore be
adjoined as new urelements without loss of generality.
\end{theorem}
\begin{proof}
(1) The $T$-strings are closed under concatenation by Lemma
\ref{lem:rows}(2), and (S1) holds of all strings. (S2): the rows differ
from one another, and none is formed by concatenation from $T$-strings,
by Lemma \ref{lem:rows}(4). (S3) is Lemma \ref{lem:rows}(6) and (S4) is
Lemma \ref{lem:rows}(1).

(2) By Proposition \ref{prop:carry}, with the axioms for the alphabet
for $A$, the axioms for $0$ and $1$ for $B$, the row of $a$ for $r(a)$,
and the formula $\exists f\,\exists w\,\Rc_T(w,f,x)$ of Definition
\ref{def:table} for $D(x)$. Condition (ii) holds by Proposition
\ref{prop:clause}(1) and condition (iii) is Lemma \ref{lem:rows}(2).
For (i), the translation of (S1) is an instance of (S1). That of (S2)
says that the rows of different letters are different, and that no row
is $xy$ with $x$ and $y$ $T$-strings. The second is Lemma
\ref{lem:rows}(4). The first is Proposition \ref{prop:written} below,
applied to each two rows; for a table that is built by pairing, as the
bytes are, it follows from Lemma \ref{lem:rows}(3) and $0\neq1$ alone. The translation of (S3) is Lemma \ref{lem:rows}(6). The
translation of an instance of (S4), for a property $\varphi$, is Lemma
\ref{lem:rows}(1) for the property $\varphi^{*}$, its clauses for the
several rows taken together.

(3) This part is at stage III of Section \ref{intro}: the words are
the free semigroup on the alphabet, $c$ is defined by recursion over
them, and the inductions are over properties that are not formulas of
the calculus. Let $c$ replace each letter by its row: $c(a)$ is the row
of $a$, and $c(xa)=c(x)c(a)$. By induction over the words,
$c(xy)=c(x)c(y)$, and every $c(x)$ is a $T$-string. Every $T$-string
that is formed from rows by finitely many concatenations is $c(x)$ for
some word $x$, by the same induction. If $c(x)=c(y)$ then $x=y$, by
induction on $x$. Let $x$ be a letter $a$: if $y$ is a letter $b$ the
rows of $a$ and $b$ are the same and $a=b$, and $y=y'b$ would make the
row of $a$ equal to $c(y')c(b)$, against Lemma \ref{lem:rows}(4). Let
$x=x'a$: $y$ is not a letter, as before, so $y=y'b$ and
$c(x')c(a)=c(y')c(b)$; by Lemma \ref{lem:rows}(6) either $c(x')=c(y')$
and $c(a)=c(b)$, whence $x'=y'$ and $a=b$, or one of the rows $c(a)$,
$c(b)$ is formed by concatenation from $T$-strings, against Lemma
\ref{lem:rows}(4). So $c$ is a one-to-one correspondence, respecting
concatenation, between the words over the alphabet and the
$T$-strings so formed. Given a structure on the alphabet, let the structure on
$0$ and $1$ have the strings $c(x)$ for individuals, $x$ an individual
of the given one, and settle each case as the given structure settles
it for the originals.
\end{proof}

\begin{remark}[the three parts stand at different levels]
Part (1) is a list of derivations in first-order logic from (S1) to
(S4), with (S4) a schema, and part (2) is a statement about such
derivations. Both hold of every model of the axioms. Part (3) is about
words. The difference is real. The axioms have models with strings
that no finite spelling reaches (Section \ref{nat}). Take the table
whose rows are $0$ and $1$: by part (1), with (S4), every string of
such a model is a $T$-string, and the words do not exhaust them. So
part (3) cannot be had for all models, and it is stated for the words.
The machine check follows the same division (Section \ref{check}).
Part (1) is derived in Isabelle/FOL. For part (2) the theorem about
derivations is proved in Isabelle/HOL, and that it applies to the
derivations of part (1) is argued in the text. Part (3) is proved in
Lean, where the words are a type with induction over all properties.
A table without rows is excluded because it would give a calculus with
no individual; Proposition \ref{prop:carry} uses a letter.
\end{remark}

\begin{remark}[spelling]
The letters $0$ and $1$ cannot keep their place beside the new
urelements. A table that has $0$ and $1$ among its rows and is
prefix-free has no other row. If the old letters are wanted in the new
alphabet they are given rows like the rest, and are spelled anew; this
is the whole cost of the adjunction.
\end{remark}

\begin{remark}[parts]
The structure built on $0$ and $1$ in (3) has only $T$-strings for
individuals, and its strings are to be cut only where rows meet. With
the rows $00$, $01$, $10$, $11$ the string $0110$ is formed from $01$
and $10$; it has $11$ in the middle, but the row $11$ is not one of
the two from which it is formed. This is why ``string'' is replaced by
``$T$-string'' in (2). The correspondence is between the larger
alphabet and a part of the smaller, not the whole of it.
\end{remark}

\begin{remark}[tabulated relations]
A relation among the rows that is given by a table, with one line for
each case in which it holds, is defined by the formula that reads the
table aloud, a disjunction with a clause for each line. So a structure
all of whose individuals and cases are tabulated is adjoined entire,
urelements and relations together. Truth tables are of this kind; so
are the addition and carry of digits. A finite holor is a table of its
entries, and finitely many finite holors, once written out, can be
treated as letters. This is the step from one level of a block
structure to the next.
\end{remark}

\begin{remark}[where the theorem stops]
An arrangement that ends in ``and so on'' is not a table but a rule,
and a rule already uses recursion: what it describes is constructed
among the strings and is not adjoined to them. The numerals are the
example. They are never urelements. They are strings over finitely
many letters, and (S4) for an alphabet has as many clauses as the
alphabet has letters, so it is a formula only for an alphabet that is
written out.
\end{remark}

None of this is new mathematics. Lemma \ref{lem:rows} is the unique
decipherability of prefix codes, and Theorem \ref{thm:adjoin}(2) is the
interpretation of concatenation over a larger alphabet in concatenation
over two letters. That the theories of strings over alphabets of
different sizes come to the same has been known since
\citet{Corcoran:1974}, who axiomatize the strings over $n$ letters for
each $n$ in second-order logic, by concatenation after Tarski and by
$n$ successors, and show all these theories synonymous
with one another and with second-order Peano arithmetic, by way of the
notation of numbers in base $n$. Most of their results, they remark, do
not hold in first-order logic. There, with induction a schema,
\citet[Section 1]{Ganea:2009} has the mutual interpretability with
Peano arithmetic for two letters and notes that the same ideas serve
for more, so that the theories over different alphabets are again tied
to one another through arithmetic. The interpretation of one theory
in another, with the quantifiers restricted to a formula, is in the
textbooks \citep[Section 2.7]{Enderton:2001}, where it is treated
through models. What is done here is done in first-order logic, with
(S4) a schema, and without the detour through numbers; the translation
is the simplest there is, letter to row;
and Proposition \ref{prop:carry} is proved for derivations, so that the
completeness theorem is not called on. What the theorem is wanted for
is the licence it gives: a construction may use as many kinds of letter
as are convenient and still have granted only two.

\section{Bytes}\label{bytes}

A \emph{byte} is a string formed from two of the sixteen strings of
four letters, one taken from the left margin of the table below and one
from its top. The table $B$ has the $256$ bytes for rows; the entry in
each cell is the name by which the byte is called, so that \by{4A} is
$01001010$.

\begin{center}
\scriptsize\ttfamily
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}c|cccccccccccccccc@{}}
 & 0000 & 0001 & 0010 & 0011 & 0100 & 0101 & 0110 & 0111 & 1000 & 1001 & 1010 & 1011 & 1100 & 1101 & 1110 & 1111\\\hline
0000 & 00 & 01 & 02 & 03 & 04 & 05 & 06 & 07 & 08 & 09 & 0A & 0B & 0C & 0D & 0E & 0F\\
0001 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 1A & 1B & 1C & 1D & 1E & 1F\\
0010 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29 & 2A & 2B & 2C & 2D & 2E & 2F\\
0011 & 30 & 31 & 32 & 33 & 34 & 35 & 36 & 37 & 38 & 39 & 3A & 3B & 3C & 3D & 3E & 3F\\
0100 & 40 & 41 & 42 & 43 & 44 & 45 & 46 & 47 & 48 & 49 & 4A & 4B & 4C & 4D & 4E & 4F\\
0101 & 50 & 51 & 52 & 53 & 54 & 55 & 56 & 57 & 58 & 59 & 5A & 5B & 5C & 5D & 5E & 5F\\
0110 & 60 & 61 & 62 & 63 & 64 & 65 & 66 & 67 & 68 & 69 & 6A & 6B & 6C & 6D & 6E & 6F\\
0111 & 70 & 71 & 72 & 73 & 74 & 75 & 76 & 77 & 78 & 79 & 7A & 7B & 7C & 7D & 7E & 7F\\
1000 & 80 & 81 & 82 & 83 & 84 & 85 & 86 & 87 & 88 & 89 & 8A & 8B & 8C & 8D & 8E & 8F\\
1001 & 90 & 91 & 92 & 93 & 94 & 95 & 96 & 97 & 98 & 99 & 9A & 9B & 9C & 9D & 9E & 9F\\
1010 & A0 & A1 & A2 & A3 & A4 & A5 & A6 & A7 & A8 & A9 & AA & AB & AC & AD & AE & AF\\
1011 & B0 & B1 & B2 & B3 & B4 & B5 & B6 & B7 & B8 & B9 & BA & BB & BC & BD & BE & BF\\
1100 & C0 & C1 & C2 & C3 & C4 & C5 & C6 & C7 & C8 & C9 & CA & CB & CC & CD & CE & CF\\
1101 & D0 & D1 & D2 & D3 & D4 & D5 & D6 & D7 & D8 & D9 & DA & DB & DC & DD & DE & DF\\
1110 & E0 & E1 & E2 & E3 & E4 & E5 & E6 & E7 & E8 & E9 & EA & EB & EC & ED & EE & EF\\
1111 & F0 & F1 & F2 & F3 & F4 & F5 & F6 & F7 & F8 & F9 & FA & FB & FC & FD & FE & FF\\
\end{tabular}
\end{center}

\begin{lemma}[bytes]\label{lem:bytes}
The table $B$ is prefix-free. The bytes therefore satisfy (S1) to (S4)
among the strings formed from them, and every structure, full or
partial, built on the $256$ bytes is strongly equivalent to one built
on the two urelements $0$ and $1$.
\end{lemma}
\begin{proof}
The table with the rows $0$ and $1$ is prefix-free. By Lemma
\ref{lem:rows}(7) so is the table with the rows $00$, $01$, $10$, $11$;
so, by the same, is the table of the sixteen strings in the margins;
and so is $B$. The rest is Theorem \ref{thm:adjoin}.
\end{proof}

No comparison of rows is needed, then, beyond $0\neq1$. In the other
direction the table of the two bytes \by{30} and \by{31} is prefix-free
among the bytes, so every structure built on $0$ and $1$ is strongly
equivalent to one built on those two bytes. Neither world of strings is
the other, since a correspondence respecting concatenation takes
letters to letters. Each is a part of the other, and ``without loss of
generality'' needs no more.

\section{Marks, pairs and sorts}\label{use}

\emph{Pairs.} Three bytes are set aside as \emph{marks}, \by{28},
\by{29} and \by{2C}, written as the two brackets and the comma. A
string of bytes none of which is a mark is an atom, and the pair of two
expressions is written with a bracket before, a comma between and a
bracket after. No doubling of letters or counting of tallies is needed
to find the comma. Formulas will need more marks than these three, and
signs of more than one byte; Section \ref{future} says how they are to
be read.

\emph{Sorts.} A byte in front of a name gives its sort. Strings are
equal only when they are the same string, so the integer and the real
that are written with the same digits are different names, and the
inclusion of the integers in the reals is a map and not an identity.
The indeterminate of a sort is a name of that sort that is no numeral,
and it is there among the formulas before any model has an individual
for it. This is the form the discipline of types takes among strings.

The sections that follow build holors and numbers on this footing.
Section \ref{holors} stays at stage I: its tables are written out and
no number occurs in a definition. Sections \ref{nat} to \ref{nonstd}
are the numbers. A number is a string, and a kind of number is given by
saying which strings are its names. Since strings are equal only when
they are the same string, each number is to have one name, and
canonical forms take the place of equivalence classes wherever they
can. Section \ref{tensors} returns to holors, now with numbers for
entries and for counting. What is proved in these sections by machine
is proved in Lean, about lists of the two letters and against the
library Mathlib; Section \ref{check} says what. The derivations from
(S1) to (S4) alone are not written out here, and where one is in the
literature this is said.

\section{Holors over tables}\label{holors}

In this section every table is written out, and no number occurs in a
definition. This is stage I of Section \ref{intro}. The picture is a
box of values with several rows of labels along its edges, one row of
labels for each dimension; two boxes are joined by matching a row of
labels of the one with a row of labels of the other and adding up.

\begin{proposition}[things written out]\label{prop:written}
Let $s$ and $t$ be strings that are written out, with any bracketing.
If they are the same string, (S1) proves $s=t$. If they are different
strings, (S1) to (S3) prove $s\neq t$. The schema (S4) is not used.
\end{proposition}
\begin{proof}
By (S1) each of the two is a letter, or a letter followed by a string
that is written out. Compare them from the front. A letter and a string
of the form $ax'$ are different by (S2), which says that no letter is of
the form $xy$. Two letters are the same letter or are different by
(S2). Let the strings be $ax'$ and $by'$, and suppose $ax'=by'$. By
(S3) either $a=b$ and $x'=y'$, or $a=bw$, or $aw=b$ for some $w$; the
last two are excluded by (S2). So if the letters $a$ and $b$ are
different the equation is refuted, and if they are the same the
question is the same question about the shorter strings $x'$ and $y'$.
The comparison ends because the strings are on the page: the induction
is over what is written and not an induction of the calculus.
\end{proof}

The proposition is checked in Lean, in the file \texttt{Written.lean},
for every model of (S1) to (S3) (Section \ref{check}). It is the reason
why stage I of Section \ref{intro} asks for no more than it does. A
table that is written out is finitely many written-out strings; that
$y$ is a row is a disjunction of equations; and an operation given by a
table is read off by such equations. Every question about particular
holors that arises in this section, what an entry is, whether two
indices are the same, what a contraction comes to, is therefore settled
by finitely many comparisons of written-out strings. Without (S4) the
calculus does not prove cancellation in general (Section
\ref{strings}); for strings that are written out it does.

\begin{definition}[values]\label{def:values}
A \emph{table of values} is a prefix-free table $K$ with two rows
marked, the \emph{zero} and the \emph{unit}, and two tabulated
operations, the \emph{sum} and the \emph{product}: each is a table that
gives a row of $K$ for every two rows of $K$. The sum and the product
are to be associative and commutative; the sum of the zero and a value
is that value; the product of the unit and a value is that value; the
product of the zero and a value is the zero; and the product
distributes over the sum.
\end{definition}

The requirements are finitely many equations between rows, and they are
verified line by line. In algebra such a $K$ is a commutative semiring.
Neither subtraction nor division is asked for.

\begin{example}[three tables of values]\label{ex:values}
\emph{Truth values.} The rows are false and true, the zero and the
unit; the sum is ``or'' and the product ``and''.

\emph{A chain.} Let the rows be written in an order. The sum of two
values is the later of the two and the product is the earlier; the zero
is the first row and the unit the last. Every chain that is written out
is a table of values in this way, and the truth values are the chain of
two. The chain of seven values is the one of most use in the
continuation of this work. With this sum no value other than the zero
has a negative: the sum of the unit and any value is the unit. A chain
has a subtraction of another kind, which is partial; it is described
with the steps below.

\emph{The two letters as a field.} The rows are $0$ and $1$, the
product is as for the truth values, and the sum of $1$ and $1$ is $0$.
Here every value has a negative, itself. The same two rows thus carry
two tables of values, and a holor of truth values is a different object
from a holor over this field.
\end{example}

\begin{definition}[holors]\label{def:holor}
An \emph{index table} is a table with at least one row; its rows are
the \emph{indices}, in the order in which they are written. A
\emph{shape} is a list of index tables, and the list may be empty. Let
$K$ be a table of values. A \emph{holor over $K$} of the empty shape is
a value, a row of $K$. A holor of the shape $I,S$ is a string formed
from one holor of the shape $S$ for each index of $I$, in the order of
$I$; so a holor of the shape $I$ alone is a $K$-string formed from one
value for each index of $I$. The \emph{entry} of a
holor at an index of its first table is the value, or the holor of the
shape $S$, that stands in the place of that index; the entry at a list
of indices, one from each table of the shape, is found by taking
entries in turn. The tables of the shape are the \emph{dimensions} of
the holor.
\end{definition}

A holor of one dimension is a row of values and a holor of two
dimensions is a table of them, written row after row. By Lemma
\ref{lem:rows}(3) a holor is cut into its values in one way; for a
holor that is on the page this is seen by reading it. The shape is not
in the string. Let the values and the indices both be the two letters:
the string $0110$ is then a holor of two dimensions, and over an index
table of four rows it is a holor of one. A holor is therefore named
with its shape in front, as its sort (Section \ref{use}). One table may
stand at several dimensions of a shape. When every index table is the
table of the two letters, a holor of $k$ dimensions is a table of
values on $k$ bits.

The definition is checked in Lean, in the file \texttt{Holors.lean}
(Section \ref{check}), where a string formed from values is a list of
them and every definition is a recursion on lists. Three things are
proved of it. The holors of a shape are exactly the strings that have
one value for each list of indices of the shape, written in the order
of those lists; so a holor is a string with entries, and the entry at a
list of indices is found by reading the string. No holor of a shape is
a beginning of another holor of that shape. And a string is cut into
holors of a given shape in one way only. By the second, the holors of
one shape over a table of values are a prefix-free table, and Theorem
\ref{thm:adjoin} applies to them: holors may be used as letters, which
is the step from one level of a block structure to the next. An index
table was required to have a row for this reason. In the file a table
without rows is admitted; a shape that has one has a single holor, the
empty list, which is no string of the calculus and cannot serve as a
letter, since writing it twice gives nothing new.

\emph{Steps.} Let $I$ be an index table. The \emph{step} of $I$ is the
table that gives, for each index other than the last, the index written
next. It is a tabulated relation in the sense of Remark ``tabulated
relations'', and it is partial: the last index has no line. A formula
that asks for the index after the last is false of every string, and a
construction that needs that index does not exist; this is the error of
an index out of bounds, and it is left an error. Steps are composed by
reading the table again, backwards as well as forwards, so that from
the fourth index one cannot go back seven places. The \emph{circular
step} has one line more, from the last index to the first. It is the
right table when the indices are the hours on a dial or the remainders
of a division, and the wrong one when they are the places in a row.
Which of the two is meant has to be said at each use. Nothing of
arithmetic enters either table: the indices are rows, and their order
is the order in which they are written.

\emph{Differences.} On a chain the steps give a partial subtraction.
Let $b$ be a value that is not later than the value $a$. The
\emph{difference} of $a$ and $b$ is the value reached from the first
row by as many steps as lead from $b$ to $a$. It is a table with one
line for each such pair, twenty-eight lines for the chain of seven. The
fourth value can be subtracted from the fifth, and the fifth cannot be
subtracted from the fourth. Read the other way the same table is a
partial \emph{sum by steps}, which has no line when the steps would run
past the last row. These are the difference and the sum of the numbers
that count the rows, kept within the table, and they are other
operations than the sum and the product of Example \ref{ex:values}. A
chain thus carries two structures: the total one of Definition
\ref{def:values}, in which contraction is defined below, and the
partial one of counting. A contraction whose sums and differences may
fail to exist is not treated in this paper. It would be wanted for
inhibition, where one value takes away from another, and it is left for
further work.

\begin{definition}[product and contraction]\label{def:contraction}
Let $A$ and $B$ be holors over $K$, of the shapes $S$ and $S'$. Their
\emph{product} is the holor of the shape $S,S'$ whose entry at a list
of indices for $S$ followed by a list for $S'$ is the product of the
entry of $A$ at the first list and the entry of $B$ at the second.

Let two dimensions of a holor $A$ carry the same index table $I$. The
\emph{contraction} of $A$ along these two dimensions is the holor whose
shape is that of $A$ with the two removed, and whose entry at a list of
indices is the sum, over the indices $i$ of $I$, of the entries of $A$
at that list with $i$ put in at both of the removed places. When the
two are the only dimensions of $A$ the contraction has the empty shape:
it is a value, the sum of the diagonal.
\end{definition}

A sum over the indices of a table that is written out is itself written
out, with one term for each row. The product of two tables in the
ordinary sense, rows against columns, is the contraction of their
product as holors along the second dimension of the first and the first
dimension of the second.

\begin{proposition}[order of contraction]\label{prop:contract}
\begin{enumerate}
\item The product of holors is associative.
\item Contractions along two pairs of dimensions that have no dimension
in common give the same holor in either order.
\item The contraction of a product $AB$ along two dimensions of $A$ is
the product of the contraction of $A$ and $B$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) The two products have the same shape, and their entries are equal
because the product of values is associative. (2) In either order the
entry is the sum of the same terms, one for each pair of an index of
the first table and an index of the second, and the sum of values is
associative and commutative. (3) The entry on the left is a sum of
products with one common factor, the entry of $B$, and the product
distributes over the sum.
\end{proof}

For holors that are on the page each part is a computation. As
statements about every shape the three parts are schemas, with one
instance for each list of tables, and the argument is the same in each
instance. In \texttt{Holors.lean} the product and the contraction are
operations on strings, over any table of values and for any shape. The
product writes, for each value of the first holor in turn, the whole of
the second multiplied by it. The contraction is defined for two
dimensions that stand anywhere in the shape, and its entries are proved
to be the sums of Definition \ref{def:contraction}. Part (1) is proved
there as it stands. Part (2) is proved for the first four dimensions,
the first pair against the second, together with the general fact that
two sums over index tables may be taken in either order. Part (3) is
proved for the first two dimensions of the first factor. For other
places the statements differ by the bookkeeping of places and are not
formalized. The file \texttt{Bridge.lean} has parts (1) and (2) for the
tables of Mathlib, as a comparison.

\begin{definition}[networks]\label{def:network}
A \emph{network} over $K$ is a table of names, its \emph{vertices},
with a tabulated function that gives each vertex a holor over $K$, and
a table of \emph{wires}. Different vertices may be given the same
holor, so that a network can have several copies of one. A wire names
two dimensions, each by its vertex and its place in the shape of that
vertex; the two belong to one vertex or to two and carry the same
index table, and no dimension is named by two wires. The dimensions that no wire
names are the \emph{exterior} dimensions, and the network lists them in
an order. The \emph{value} of the network is the holor got by forming
the product of the holors of the vertices and contracting along every
wire, with its dimensions taken in the order of that list.
\end{definition}

By Proposition \ref{prop:contract} the wires may be contracted in any
order, and each as soon as the two vertices it joins have been
multiplied. The list of the exterior dimensions is needed because the
product of holors puts the dimensions of the first before those of the
second, and the order of the vertices in a network should not matter.
The entry of the value at a list of exterior indices is found thus: for
each way of giving an index to every wire, multiply the entries of the
vertices at the indices so given, and add the products over all the
ways. When every index table is the table of the two letters and $K$ is
a field, this is the tensor network of \citet[Section 2.1]{OpenAI:2026},
whose vertices are tables on bits.

\begin{example}[three networks]\label{ex:networks}
Two tables $R$ and $S$ and a wire from the second dimension of $R$ to
the first of $S$ have the product of the tables for their value. Three
tables with three wires, from each to the next and from the last to the
first, have no exterior dimension, and the value is a single value: the
sum of the diagonal of the product of the three. A table whose two
dimensions are joined by a wire has the sum of its diagonal for its
value.
\end{example}

\emph{Relations.} Let a structure in the sense of Definition
\ref{def:structure} have its individuals written out, as the rows of an
index table $I$. A predicate of two places is then a holor of the shape
$I,I$ over the truth values, and over a table of three rows, true,
false and unsettled, when the structure is partial. A predicate of more
places has one dimension for each place. Strongly equivalent structures
have the same holors, when their individuals are listed in
corresponding order. This is the reading of relations on which the
tensor logic of \citet{Domingos:2025} rests, and its two operations are
operations on tables. For a relation $R$ of the shape $I,J$ and a
relation $S$ of the shape $J,L$, the \emph{join} is the holor of the
shape $I,J,L$ that is true at $i,j,k$ when $R$ is true at $i,j$ and $S$
at $j,k$. The \emph{projection} of the join along its middle dimension
is the holor of the shape $I,L$ that is true at $i,k$ when the join is
true at $i,j,k$ for some $j$. A rule such as ``$x$ is a grandparent of
$z$ if $x$ is a parent of some $y$ that is a parent of $z$'' is a join
followed by a projection. The two together are the value of the first
network of Example \ref{ex:networks} over the truth values. Over a
chain the same network grades the relation: its entry at $i,k$ is the
greatest value, over $j$, of the lesser of $R$ at $i,j$ and $S$ at
$j,k$. The product of relations is associative; this is checked in
\texttt{Bridge.lean} for relations between finite sets of any sizes.

\emph{In Mathlib} a rectangular arrangement of entries of any type,
with a list of numbers for its shape, is a \emph{holor}. No field is
asked of the entries. Holors of one shape are added when the entries
have a sum, the product of two holors is defined when the entries have
a product and has the two shapes one after the other for its shape. A
ring is asked for only where a holor is decomposed into unit rows
multiplied by its slices, and in the bounds on rank that are built on
that. The library has no contraction of a holor
along chosen dimensions, and so no networks. An index is there a list
of numbers, each below the number of its dimension, and a list that
breaks a bound is no index; no arithmetic on indices is provided. This
is the partial convention of the steps above. Elsewhere the library
takes the two other conventions: in its type of the numbers below $n$
the successor of the last is the first, and among its natural numbers
seven subtracted from four is zero (examples in \texttt{Bridge.lean}).

\section{Relations, functions, automata}\label{rel}

The calculus has one operation, concatenation, and its variables stand
for strings. It has no general notion of relation, of function, or of
rule. This section says how each is had, and how monoids, categories,
regular expressions, automata and transducers are built from them. Each
notion comes in two forms: as a table, at stage I, and as a formula
with proofs, at stage II.

\begin{definition}[domains, relations, functions]\label{def:rel}
A \emph{domain} is a formula $D(x)$ with one free variable, and its
\emph{individuals} are the strings that satisfy it. A \emph{relation}
of $k$ places is a formula with $k$ free variables. A relation
$\varphi(x,y)$ is a \emph{function} from the domain $D$ to the domain
$E$ if it is proved from (S1) to (S4) that for every individual $x$ of
$D$ there is exactly one $y$ with $\varphi(x,y)$, and that this $y$ is
an individual of $E$. It is a \emph{partial function} if ``at most
one'' is proved in place of ``exactly one''. A function of two
arguments is a relation of three places, and so on. The
\emph{composite} of $\varphi$ and $\psi$ is the relation
$\exists y\,(\varphi(x,y)\wedge\psi(y,z))$. Two relations are
\emph{equal as relations} if it is proved that they hold of the same
individuals.
\end{definition}

A rule, in the sense in which the word has been used since Section
\ref{intro}, is a function in this sense. The composite of two
functions is a function, and composition is associative, both by logic
alone. Three things are to be noted.

\emph{Tables.} When $D$ is a table, a relation on its rows may be given
by a table, as in Remark ``tabulated relations'', and a function from
the rows of $D$ to the rows of a prefix-free table $E$ is given by one
row of $E$ for each row of $D$. Such a function is a holor of the shape
$D$ over $E$ (Definition \ref{def:holor}). The functions from $D$ to
$E$ are then finitely many strings, they can be written out as a table,
and ``for every function from $D$ to $E$'' is a conjunction. The sum
and the product of a table of values and the step of an index table are
of this kind, and every question about them is settled at stage I.

\emph{Names.} A relation given by a formula is a string, since a
formula is one. Equality as relations is another thing than equality of
strings: a relation has many names, as a real has (Section \ref{reals}
below defines a real as a function from the numerals to the rationals
with one further proof).

\emph{No domain of functions.} When $D$ is given by a rule, the
functions from $D$ to $E$ are not the individuals of a domain. The
variables of the calculus stand for strings, so a statement about every
function is a schema, with one instance for each formula, as
Proposition \ref{prop:carry} is. It becomes a single statement when
formulas and proofs are themselves treated as strings (Section
\ref{future}), and it is then a statement about the functions that have
names.

\begin{definition}[monoids and categories]\label{def:monoid}
A \emph{monoid} is a domain $M$ with a function of two arguments from
$M$ to $M$, the product, and an individual $e$, the unit, together with
proofs that the product is associative and that $ex=x$ and $xe=x$ for
every individual $x$.

A \emph{category} is a domain of \emph{objects} and a domain of
\emph{arrows}; two functions from the arrows to the objects, the
\emph{source} and the \emph{target}; a function from the objects to the
arrows, the \emph{identity}; and a partial function of two arguments
from the arrows to the arrows, the \emph{composite}, which has a value
exactly when the target of the first arrow is the source of the second;
together with proofs that the composite is associative and that the
identities are units for it.
\end{definition}

Groups, rings and the other structures of algebra are defined in the
same manner: domains, functions, and proofs of equations. Where the
individuals have one name each, the equations are equations between
strings. Where an individual has many names, a relation of equivalence
is given with the domain, and the functions are proved to respect it.

\begin{example}[monoids]\label{ex:monoids}
The strings with the empty string are a monoid under concatenation, by
(S0) and (S1) of Appendix A. The $T$-strings of any table
are closed under concatenation (Lemma \ref{lem:rows}(2), which does not
need the table to be prefix-free). When the table is prefix-free, a
$T$-string is formed from rows in one way, and Theorem \ref{thm:adjoin}
says that the $T$-strings are a copy of the strings over an alphabet
with one letter for each row. A table of values carries two monoids,
the sum with the zero and the product with the unit. A monoid that is
written out is a table with a tabulated product, and what is asked of
it is finitely many equations between rows. The functions from a table
$D$ to itself are such a monoid under composition. The numerals with
addition (Section \ref{nat}) are a monoid given by rules.
\end{example}

\begin{example}[categories]\label{ex:categories}
Let $K$ be a table of values, and let a stock of index tables be
written out. Take the index tables for objects, and for the arrows from
$I$ to $J$ the holors of the shape $I,J$ over $K$. The composite is the
product of tables, a contraction; the identity of $I$ is the table that
has the unit where the two indices are the same and the zero elsewhere.
The composite is associative by Proposition \ref{prop:contract}. Over
the truth values the arrows are the relations between the rows of $I$
and the rows of $J$, and the composite is the join followed by the
projection. Over a chain they are relations with grades. A monoid is a
category with one object. The domains and the functions between them,
taken up to equality as relations, satisfy the equations of a category;
this is a statement about formulas, a schema, and no category in the
sense of Definition \ref{def:monoid} until formulas are strings.
\end{example}

\emph{Regular expressions.} Let $T$ be a table, the alphabet; its rows
are here called letters. A \emph{regular expression} over $T$ is a
letter, or one of $(r|r')$, $(rr')$ and $(r)^+$ for regular expressions
$r$ and $r'$. To each expression $r$ belongs a formula $L_r(z)$, which
says that $z$ is \emph{denoted} by $r$:
\begin{center}
\begin{tabular}{@{}ll@{}}
$L_t(z)$ & $z=t$, for a letter $t$;\\
$L_{(r|r')}(z)$ & $L_r(z)\vee L_{r'}(z)$;\\
$L_{(rr')}(z)$ & $\exists x\,\exists y\,(z=xy\wedge L_r(x)\wedge
L_{r'}(y))$;\\
$L_{(r)^+}(z)$ & $\exists f\,\exists w\,\Rc_{L_r}(w,f,z)$, the formula
of Definition \ref{def:table} with $L_r(y)$ in the place of $T(y)$.
\end{tabular}
\end{center}
The iteration is the construction of the $T$-strings, applied to a
formula. By Proposition \ref{prop:clause}(1), in which $T(y)$ may be
any formula, $z$ is denoted by $(r)^+$ if and only if $z$ is denoted by
$r$, or $z=xt$ with $x$ denoted by $(r)^+$ and $t$ denoted by $r$.
There is no empty string, and so the iteration is of one or more; with
the axioms (S0) to (S4$'$) the star is the empty string or the plus. An
expression that is written out has its formula written out. In bytes an
expression is a string, with marks for the brackets, the bar and the
plus.

\begin{definition}[automata]\label{def:automaton}
An \emph{automaton} is given by three tables: a prefix-free table $A$
of letters; a prefix-free table $Q$ of \emph{states}, one of them
marked \emph{initial} and some marked \emph{final}; and a table of
\emph{transitions}, each a state, a letter and a state. A string $w$ is
a \emph{run} to the state $q$ on the string $z$, with frame $f$, if
\begin{enumerate}
\item[(A1)] $f$ is not a part of $qz$;
\item[(A2)] $w$ ends in $fqzf$;
\item[(A3)] whenever a beginning of $w$ is $fyf$, with $f$ not a part
of $y$, then $y=q'a$ for some transition from the initial state by the
letter $a$ to the state $q'$;
\item[(A4)] whenever a beginning of $w$ is $ufyf$, with $f$ not a part
of $y$, there are a transition from $p$ by $a$ to $q'$ and a string $x$
such that $f$ is not a part of $px$, $u$ ends in $fpx$, and $y=q'xa$.
\end{enumerate}
The string $z$ \emph{leads to} $q$ if there is a run to $q$ on $z$ with
some frame, and $z$ is \emph{accepted} if it leads to a final state.
\end{definition}

An entry of a run is a state followed by the beginning of $z$ that has
been read. Since $Q$ is prefix-free, the state is cut off in one way
(Lemma \ref{lem:rows}(3)). The conditions are a formula of the language
of concatenation, as in Definition \ref{def:table}: the ``some
transition'' of (A3) and (A4) is a disjunction with one clause for each
row of the table of transitions. So ``$z$ is accepted'' is a formula
with one instance for each automaton, as $T(y)$ has one for each table.
The $T$-strings are the strings accepted by the automaton with a single
state and a transition for each row.

\begin{proposition}[runs]\label{prop:runs}
A string $z$ leads to the state $q$ if and only if $z$ is a letter $a$
and there is a transition from the initial state by $a$ to $q$, or
$z=xa$, where $x$ leads to a state $p$ and there is a transition from
$p$ by $a$ to $q$.
\end{proposition}
\begin{proof}
By machine, in the file \texttt{Runs.thy}. From left to right the run
is read off, with any frame. If $w=fyf$ then $y=qz$ and, by (A3),
$y=q'a$; so $q=q'$ and $z=a$ by Lemma \ref{lem:rows}(3). If $w=ufyf$
then (A4) gives $qz=q'xa$, whence $q=q'$ and $z=xa$, and $uf$ is a run
to $p$ on $x$. From right to left a run is lengthened, by Proposition
\ref{prop:frames}(3), and the frame has to be chosen with care, because
the earlier entry $px$ is not a part of the later entry $qxa$. Let $m$
be a run of ones that is a part of no state and not of $z$. Then $mm$
is not a part of $px$ for any state $p$ and any beginning $x$ of $z$: a
part of $px$ lies in $p$, or in $x$, or across the place where they
meet, and in the last case one of its two halves lies in $p$ or in $x$.
The frame is $0mm$.
\end{proof}

Whether a string on the page is accepted by an automaton on the page is
found, by the proposition, by reading the string letter by letter and
keeping the table of the states reached.

\begin{definition}[transducers]\label{def:transducer}
A \emph{transducer} is an automaton each of whose transitions carries a
string besides, its \emph{output}. A string $w$ is a \emph{run} to the
state $q$ on $z$ with the output $o$, with frames $f$ and $g$, if
\begin{enumerate}
\item[(T1)] $g$ is unbordered and is a part neither of $z$ nor of $o$,
and $f$ is not a part of $qzgo$;
\item[(T2)] $w$ ends in $fqzgof$;
\item[(T3)] whenever a beginning of $w$ is $fyf$, with $f$ not a part
of $y$, then $y=q'ago'$ for some transition from the initial state by
the letter $a$ to the state $q'$ with the output $o'$;
\item[(T4)] whenever a beginning of $w$ is $ufyf$, with $f$ not a part
of $y$, there are a transition from $p$ by $a$ to $q'$ with the output
$o'$ and strings $x$ and $r$ such that $g$ is a part neither of $x$ nor
of $r$, $f$ is not a part of $pxgr$, $u$ ends in $fpxgr$, and
$y=q'xagro'$.
\end{enumerate}
The string $z$ is \emph{taken to} $o$, reaching $q$, if there is such a
run with some frames. In symbols, with $U(g)$ for
$\forall k\,(\Bg(k,g)\wedge\En(k,g)\rightarrow k=g)$, the run is the
formula
\begin{multline*}
U(g)\wedge\neg\Pt(g,z)\wedge\neg\Pt(g,o)\wedge\neg\Pt(f,qzgo)\wedge
\En(fqzgof,w)\;\wedge\\
\forall b\,\forall y\,\Bigl[\Bg(b,w)\wedge\neg\Pt(f,y)\;\rightarrow\;
\bigl(b=fyf\rightarrow\textstyle\bigvee_{(i,a,o',q')}\,y=q'ago'\bigr)\;
\wedge\\
\forall u\,\bigl(b=ufyf\rightarrow\textstyle\bigvee_{(p,a,o',q')}
\exists x\,\exists r\,(\neg\Pt(g,x)\wedge\neg\Pt(g,r)\wedge
\neg\Pt(f,pxgr)\wedge\En(fpxgr,u)\wedge y=q'xagro')\bigr)\Bigr],
\end{multline*}
where the first disjunction is over the transitions from the initial
state $i$ and the second over all transitions.
\end{definition}

An entry of a run holds the state, the beginning read, and the output
so far, the last two kept apart by the second frame. The second frame
has to be unbordered, so that it occurs once in $zgo$ and the entry is
read in one way; the first need not be, as in Definition
\ref{def:table}. The clause that the formula is meant to satisfy is
that of Proposition \ref{prop:runs} with outputs: $z$ is taken to $o$,
reaching $q$, if and only if $z$ is a letter $a$ and there is a
transition from the initial state by $a$ to $q$ with the output $o$,
or $z=xa$ and $o=ro'$, where $x$ is taken to $r$, reaching $p$, and
there is a transition from $p$ by $a$ to $q$ with the output $o'$. The
clause is derived from (S1) to (S4) by machine, in the file
\texttt{Transducers.thy}. One step has no counterpart for automata: a
second frame that serves for $x$ and $r$ may be a part of $xa$ or of
$ro'$, and so it is shown, by induction on the beginnings of $z$, that
a run with one second frame can be exchanged for a run with any other
that is unbordered and a part neither of $z$ nor of $o$.

``$z$ is taken to $o$'' is a relation in the sense of Definition
\ref{def:rel}, and when the table of transitions has at most one row
for each state and letter it is a partial function. There is no empty
string, so every transition writes something; a transition that is to
be silent writes a blank. When the output of a transition depends only
on the state it leads to, the transducer is a Moore automaton. The
correspondence $c$ of Theorem \ref{thm:adjoin} is the transducer with
one state that writes its row for each letter.

\emph{Automata as holors.} The table of transitions of an automaton is
a relation of three places, and so a holor of the shape $Q,A,Q$ over
the truth values (Section \ref{holors}). For a letter $a$ its entries
at $a$ are a table of the shape $Q,Q$, and the table for a string is
the product of the tables for its letters; this is the monoid of the
automaton, a monoid written out (Example \ref{ex:monoids}). Over the
numerals the same contraction counts the runs in place of saying
whether there is one. Two automata on one letter are the tables of
Section \ref{holors} read as machines: the circular step of an index
table is a wheel, which returns to its first state, and the step is a
chain, which stops at its last. A state may itself be the name of an
automaton, since a table is a string. An automaton whose states contain
automata is then one string cut at two levels, as a block structure is
(Section \ref{tensors}), and the depth of such nesting is a number on
the page. The clustered automata of \citet{Kornai:2025} are of this
kind, with the inner automata driving the outer.

Propositions \ref{prop:clause}, \ref{prop:tally}(1) and
\ref{prop:runs} and the clause for transducers are four instances of
one statement, which is proved once, in the file \texttt{Records.thy}:
a recursion with any first entries and any relation between an entry
and the next has a record, provided frames can be found that are a part
of no entry. What is defined here is the footing. The classical theorems, that the
strings accepted by automata are those denoted by regular expressions,
that an automaton can be made deterministic, and the rest, are not
proved in this paper; Section \ref{future} lists them.

\section{Natural numbers}\label{nat}

\begin{definition}[numerals]\label{def:num}
A \emph{numeral} is the string $0$, or a string that begins with $1$.
A \emph{tally} is a run of ones: a string of which $0$ is not a part.
\end{definition}

Numbers are written in base two with the greatest digit first, and no
number is written in two ways. The digits are here the letters $0$ and
$1$ themselves. When numerals stand among other signs the digits are
the bytes \by{30} and \by{31}, and by Lemma \ref{lem:bytes} nothing
changes.

The successor is to satisfy
\[
s(0)=1,\qquad s(1)=10,\qquad s(x0)=x1,\qquad s(x1)=s(x)0 ,
\]
a table of two lines, for the last digit and for the carry. It is not
defined by these equations. (S4) is induction on the notation: it
passes from $x$ to $x0$ and to $x1$, from a number to its double and to
the successor of its double, and it does not pass from $x$ to $s(x)$.
So a numeral is first tied to its tally, by a recursion that follows
the notation and has a record in the manner of Definition
\ref{def:table}. The successor is then defined from the tallies, and
the four equations are proved of it.

\begin{definition}[the numeral of a tally]\label{def:tally}
A string $w$ is a \emph{record} of $x$ and $t$ with frame $f$ if
\begin{enumerate}
\item[(N1)] $0$ is not a part of $t$, and $f$ is not a part of $x0t$;
\item[(N2)] $w$ ends in $fx0tf$;
\item[(N3)] whenever a beginning of $w$ is $fyf$, with $f$ not a part
of $y$, then $y=101$;
\item[(N4)] whenever a beginning of $w$ is $ufyf$, with $f$ not a part
of $y$, there are strings $c$ and $r$ such that $0$ is not a part of
$r$, $f$ is not a part of $c0r$, $u$ ends in $fc0r$, and $y$ is
$c00rr$ or $c10rr1$.
\end{enumerate}
Write $x=I(t)$ if there is a record of $x$ and $t$ with some frame. In
symbols, $\mathrm{N}(w,f,x,t)$ is the formula
\begin{multline*}
\neg\Pt(0,t)\;\wedge\;\neg\Pt(f,x0t)\;\wedge\;\En(fx0tf,w)\;\wedge\;
\forall b\,\forall y\,\Bigl[\Bg(b,w)\wedge\neg\Pt(f,y)\;\rightarrow\;
\bigl(b=fyf\rightarrow y=101\bigr)\;\wedge\\
\forall u\,\bigl(b=ufyf\rightarrow
\exists c\,\exists r\,(\neg\Pt(0,r)\wedge\neg\Pt(f,c0r)\wedge
\En(fc0r,u)\wedge(y=c00rr\vee y=c10rr1))\bigr)\Bigr],
\end{multline*}
and $x=I(t)$ stands for $\exists f\,\exists w\,\mathrm{N}(w,f,x,t)$.

The string $y$ is the \emph{successor} of $x$, written $y=s(x)$, if
$x=0$ and $y=1$, or $x=I(t)$ and $y=I(t1)$ for some $t$.
\end{definition}

An entry of the record is a numeral, the letter $0$, and the tally of
the numeral. The $0$ between them is the last $0$ of the entry, since a
tally has none, and so an entry is read in one way. The record of the
numeral $101$ has three entries, one for each beginning of the numeral:
\[
1\,0\,1,\qquad 10\,0\,11,\qquad 101\,0\,11111 .
\]
Each entry is formed from the one before it. The numeral gains a digit
and the tally is doubled, with one stroke more if the digit is $1$. The
numeral $0$ has no tally, since there is no empty string.

\begin{proposition}[tallies]\label{prop:tally}
From (S1) to (S4):
\begin{enumerate}
\item $x=I(t)$ if and only if $x=1$ and $t=1$, or there are $c$ and $r$
with $c=I(r)$ such that $x=c0$ and $t=rr$, or $x=c1$ and $t=rr1$.
\item Every numeral other than $0$ is $I(t)$ for exactly one $t$, and
this $t$ is a tally. Every tally $t$ has exactly one $x$ with $x=I(t)$,
and this $x$ is a numeral other than $0$.
\end{enumerate}
\end{proposition}
\begin{proof}
By machine, in the files \texttt{Tally.thy} and \texttt{Peano.thy}
(Section \ref{check}). (1) is proved as Proposition
\ref{prop:clause}(1) was, with one difference. There an earlier entry
was a part of every later one, so that a frame which is not a part of
the last entry is a part of none. Here $101$ is an entry of the record
of $10$ and is not a part of $10011$. The frame is therefore taken to
be $0$ followed by a run of ones that is not a part of the last entry.
Such a run is a part of no earlier entry, because a run of ones that is
a part of $c0r$ is a part of $c$ or of $r$. (2) By (S4) on $x$, from
(1) and three facts about runs of ones: $r1=1r$; $rr=uu$ only if $r=u$;
and $rr$ is never $uu1$. That every tally belongs to a numeral needs
one thing more: if $x=I(t)$, then $y=I(t1)$ for some $y$. This is again
by (S4) on $x$. For $x0$ the numeral is $x1$.
For $x1$ it is $y0$, where $y$ is the numeral found for $x$: this is
the carry, and it is the one place where it occurs.
\end{proof}

\begin{proposition}[Peano's axioms]\label{prop:peano}
From (S1) to (S4), a property being a formula:
\begin{enumerate}
\item Every numeral has exactly one successor, and it is a numeral.
\item If $x$ and $y$ are numerals and $s(x)=s(y)$, then $x=y$.
\item No numeral has $0$ for its successor.
\item A property that holds of $0$, and of $s(x)$ whenever it holds of
the numeral $x$, holds of every numeral.
\item $s(0)=1$ and $s(1)=10$, and for $x$ a numeral other than $0$,
$s(x0)=x1$ and $s(x1)=s(x)0$.
\end{enumerate}
\end{proposition}
\begin{proof}
By machine, in the file \texttt{Peano.thy}. Parts (1) to (3) and (5)
are read off from Proposition \ref{prop:tally}; in (5) the last
equation says that the double of $r1$ is $rr11$. For (4) let $\varphi$
hold of $0$ and pass to successors. Then $\varphi$ holds of $I(t)$ for
every tally $t$, by induction along the tallies, which is an instance
of (S4): $I(1)$ is the successor of $0$, and $I(t1)$ is the successor
of $I(t)$. Every numeral other than $0$ is an $I(t)$.
\end{proof}

The derivation is in first-order logic, with (S4) a schema, and so the
proposition holds in every model of (S1) to (S4). It is a statement
about the successor in the notation of base two: that it is total and
one to one, that $0$ is not a successor, the schema of induction, and
the equations of the carry. The sum and the product do not occur in it.
That the theory of strings with (S4) interprets the whole of first-order
Peano arithmetic, sum and product included, is the theorem of
\citet[Section 1]{Ganea:2009}, for numbers written as tallies; it is
not proved again here. Proposition \ref{prop:tally}(2) carries
arithmetic from the tallies to the numerals. The sum of two tallies is
their concatenation. Their product has a record in the manner of
Definition \ref{def:tally}, whose entries are a tally $r$, the letter
$0$ and a tally $p$: the first entry is $1\,0\,u$, and the entry after
$r\,0\,p$ is $r1\,0\,pu$, so that the entry with $r=t$ has for $p$
the product of $t$ and $u$. For numerals $x=I(t)$ and $y=I(u)$ the sum
is then $I(tu)$ and the product is $I(p)$. The numeral $0$ has no tally
and is treated apart: $0+y=y$, $x+0=x$, and a product with $0$ is $0$.
These definitions are not formalized, and nothing in the paper is
derived from them.

The first four statements are proved a second time, in the file
\texttt{Peano.lean}, for one model, the lists of the two letters, with
the successor defined by Lean's own recursion on the digits and with
induction over all properties: stage III of Section \ref{intro}. That
this proof uses no numbers is not evident from a proof in Lean, whose
library has the natural numbers built in and uses them in unexpected
places: it proves that the two letters are different, and that an empty
list is not a nonempty one, by numbering the cases. The file therefore
ends with an audit. It walks through everything on which the four
theorems depend, definitions and proofs alike, and reports that the
type of natural numbers is not among them, and that no axiom is. A
first version of the proofs, written with the automation of Lean, was
reported by the same audit to depend on the numbers. The file
\texttt{Bridge.lean} adds the comparison: the numerals correspond one
to one to the natural numbers of Lean, the successor answers to adding
one, and the numeral of a number is the list of its binary digits in
Mathlib read backwards.

\emph{Standard numbers.} The numerals that can be written are $0$, its
successor, the successor of that, and those that are reached by going
on. No axioms of first order that these satisfy exclude a number that
is reached by no going on: Section \ref{nonstd} adjoins one, and
Proposition \ref{prop:nu} shows that no contradiction follows. The
schema (S4) does not exclude it, since a schema speaks only of the
properties that formulas express, and no formula tells the new number
from the numerals that are large enough (Proposition \ref{prop:nu}).
What
excludes it is (S4) for all properties: being reached from $0$ holds of
$0$, passes from $x$ to $s(x)$, and so holds of every numeral. This
reading is of second order. The closing clause of Definition
\ref{def:strings}, that the strings are the letters and what
concatenation forms from strings, says it in words. Tarski's Axiom 5
and the axioms of \citet{Corcoran:1974} take it, and under it the
strings are determined up to a correspondence that respects
concatenation, as the numbers are by Peano's axioms of second order. It
is a graft on the calculus of Definition \ref{def:strings} and no part
of it. The paper uses the graft in the Lean files and in
\texttt{Interp.thy}, where strings or formulas are a type with
induction over all properties. Proposition \ref{prop:peano} does not
use it.
Everything derived in Isabelle/FOL holds in every model of (S1) to
(S4), the models with numbers beyond the numerals included.

Addition is defined by the recursion on ends that is taught in school,
from the table of the sum of two digits and a carry, which has eight
lines. Multiplication is defined from addition: $0\cdot y=0$ and
$x\cdot 0=0$, and for
$x$ other than $0$ and $y$ a numeral other than $0$,
\[
x\cdot 1=x,\qquad x\cdot(y0)=(x\cdot y)0,\qquad
x\cdot(y1)=(x\cdot y)0+x .
\]
A shorter numeral precedes a longer one, and of two numerals of one
length the one that has $0$ at the first place where they differ
precedes the other. That this sum and this product agree with those
carried over from the tallies is to be proved, and is not proved here.
The work is light because the numerals are short:
the record of an addition is about as long as the numerals added,
where with tallies it is as long as the numbers are large.

\section{Integers and rationals}\label{intrat}

An \emph{integer} is a numeral, or the minus sign followed by a numeral
other than $0$. A \emph{rational} is an integer, or an integer $p$, the
stroke, and a numeral $q$ greater than $1$, where $p$ is not $0$ and no
numeral greater than $1$ divides both $q$ and the numeral of $p$. The
minus sign and the stroke are marks, and the names of each kind carry
their sort in front.

Every integer and every rational has one name, so that equality of
numbers is equality of strings and is settled by comparing them. The
operations compute a name and then reduce it: for the integers by the
table of signs, for the rationals by the algorithm of Euclid, a
recursion whose record is bounded by the length of the names. That the
integers form an ordered ring and the rationals an ordered field is
then to be proved of these operations. The numbers of Lean are built in
the same manner. Its integers are the natural numbers and the negatives
of successors, each with one representation, and its rationals are
pairs of a numerator and a nonzero denominator with no common divisor.

Negative numbers and fractions were once ideal elements. Here nothing
is adjoined for them: they are names, formed from the names already at
hand.

\section{Real numbers}\label{reals}

\begin{definition}[reals]\label{def:real}
A \emph{real} is a rule that gives for every numeral $n$ a rational
$q_n$, together with a proof from (S1) to (S4) that
$|q_m-q_n|\le 2^{-m}+2^{-n}$ for all numerals $m$ and $n$. A rule is a
formula $\rho(n,q)$ for which it is proved that for every numeral $n$
exactly one rational $q$ satisfies it.

Let $\rho$ and $\sigma$ be reals with the rationals $q_n$ and $r_n$.
They are \emph{equal as reals} if $|q_n-r_n|\le 2\cdot 2^{-n}$ for
every $n$, and $\rho$ is \emph{less} than $\sigma$ if
$q_n+2\cdot 2^{-n}<r_n$ for some $n$. Their \emph{sum} is the rule that
gives $q_{n+1}+r_{n+1}$ at $n$.
\end{definition}

A real is a string, since a formula is one. The reals are therefore
countable, and equality as reals is not equality of strings: one real
has many names. That $\rho$ is less than $\sigma$ has, when it is so, a
witness: one numeral $n$ and the two rationals $q_n$ and $r_n$. That
they are equal is a statement about every $n$.

The definition does not promise that the witness can be computed. A
rule is a formula with a proof that it gives one value, and the proof
may use the law of the excluded middle. Let $q_n$ be $0$ for every $n$
if a certain search among the strings comes to an end, and $1$ for
every $n$ if it does not. This is a real by the definition: one value
is proved to exist, and the bound holds because the sequence is
constant. It is $0$ or $1$, and to say which is to decide whether the
search ends; no procedure does this for every search. Call a rule
\emph{effective} if it comes with a procedure that finds $q_n$ from
$n$ and a proof that it does; this is so, for one, when every search in
the formula is bounded. For effective reals, that $\rho$ is
less than $\sigma$ is confirmed, when it is so, by computing far
enough, and the rules of Example \ref{ex:sqrt2} are effective. The
definition is kept wide, with the effective reals as the part for which
the claims of computation are made. Which of the two the mathematics of
physics needs is a part of the question left open below. The rational $q$ is the real that gives $q$ at every
$n$, and the inclusion of the rationals is this map.

The reals of analysis are complete: every sequence of them that
converges in itself has a limit. Here a sequence of reals is itself a
rule, and it has a limit when a rule gives its modulus of convergence;
the limit is then given by a rule. Nothing is said of sequences that no
rule gives. In Mathlib the reals are the sequences of rationals that
converge in themselves, taken up to the sequences that tend to $0$, and
all sequences are admitted, a sequence being a function. Every real of
Definition \ref{def:real} gives such a sequence and so names one real
of Mathlib; reals equal in the sense above name the same one, and the
order and the sum agree. The reals of this paper are names for countably
many of the reals of the library. A theorem of analysis that rests on
the completeness of all sequences, such as the least upper bound of a
bounded set of reals, is therefore not had here by pointing at the
library. Whether the mathematics of physics can be carried by the reals
that rules give is the part of the aim of Section \ref{intro} that this
paper leaves open.

\begin{example}[$\sqrt{2}$ is a table]\label{ex:sqrt2}
An ordinary algebraic irrational needs no completed infinite object:
it has three finite presentations, and the maps between them are
coercions in the sense of Section \ref{use}.

First, as a table. A complex number can be presented as a two by two
table of reals, and the same move handles $\sqrt{2}$, which is the
two by two table of rationals
$\left(\begin{smallmatrix}0&2\\1&0\end{smallmatrix}\right)$, whose
square is twice the unit table, and $a+b\sqrt{2}$ is the table
$\left(\begin{smallmatrix}a&2b\\b&a\end{smallmatrix}\right)$. These
add and multiply as tables of rationals, the field
$\mathbb{Q}(\sqrt{2})$ consists of exactly these, and the table for
$\sqrt{2}$ is the companion table of its minimal polynomial $x^2-2$;
the conjugate $a-b\sqrt{2}$ is obtained by changing the sign of the
two off-diagonal entries. The irrational is not a new urelement; it
is a table, adjoined in the spirit of Theorem \ref{thm:adjoin}.

Second, as a pair with a tabulated arithmetic. The individuals are
pairs $(a,b)$ of rationals, $\sqrt{2}$ is $(0,1)$, and
$(a,b)(c,d)=(ac+2bd,ad+bc)$, an operation that reads a finite table
aloud; whether $a+b\sqrt{2}$ is positive is settled by a finite table
comparing $a^2$ with $2b^2$ and the signs of $a$ and $b$. For an
algebraic irrational in general a finite name is the pair of
its minimal polynomial and an isolating rational interval, the
interval choosing the root. One number has many such names, since the
intervals from $1$ to $2$ and from $1$ to $3/2$ both isolate the
positive root of $x^2-2$; a rule that fixes the interval would make the
name canonical, and none is needed here. Isolation is settled by the finite sign
tables of Sturm, arithmetic runs through resultants, and the first
order algebra of such numbers is decidable \citep[Note 15]{Tarski:1951}.
Computer algebra represents them in exactly this way.

Third, as a real in the sense of Definition \ref{def:real}: the $n$th
digit of the base two expansion is settled by testing whether the
square of the current approximation, enlarged by $2^{-n}$, is at most
$2$. The rule is a short string, its searches are bounded, and the
modulus of convergence is on its face: the approximation after $n$
digits is within $2^{-n}$ of $\sqrt{2}$.

The three presentations begin with different sort bytes and are
different strings; the maps between them are coercions, never
identities, as with the integer and the real written with the same
digits. The algebraic numbers taken together are countable, and each
one is given by a rule.
\end{example}

\section{An infinite number}\label{nonstd}

The empty string was adjoined as an ideal element in Exercise
\ref{ex:empty}. An infinite number is adjoined in the same way, and
with it come the infinitesimals of \citet{Robinson:1966}. His
enlargement is in the first place a set of sentences, consistent
because every finite part of it is (his Sections 2.5 and 2.9), and the
models come afterwards. Here the sentences are kept and no model is
taken.

What a new constant can prove is settled by one theorem, which is
about any calculus of first order and any conditions.

\begin{theorem}[ideal elements]\label{thm:ideal}
Let $T$ be a set of formulas, and $c$ a constant that occurs in none of
them. Let $\Gamma$ be any set of formulas $\gamma(c)$, the
\emph{conditions} on $c$. Then $T$ together with $\Gamma$ proves
$\varphi(c)$ if and only if there are finitely many conditions in
$\Gamma$ such that $T$ proves: every $x$ that meets these conditions
satisfies $\varphi(x)$. Here $\gamma(x)$ and $\varphi(x)$ are
$\gamma(c)$ and $\varphi(c)$ with a new variable $x$ put for $c$.
\end{theorem}
\begin{proof}
By machine, in the file \texttt{Ideal.thy} (Section \ref{check}), for
the calculus of eight rules of Proposition \ref{prop:carry}. From right
to left, put $c$ for $x$. From left to right there are three steps. A
derivation uses finitely many of its assumptions. Those among them that
are conditions are moved to the front of the formula derived, as the
hypotheses of an implication, so that the assumptions left are all in
$T$. And a derivation remains a derivation when a constant is replaced
throughout by a variable; since $c$ now occurs in no assumption, the
variable can be generalized.
\end{proof}

An ideal element therefore proves exactly what finitely many of its
conditions force on every individual. Two cases are worth stating. The
calculus with $c$ is inconsistent if and only if $T$ proves, of some
finitely many conditions, that no $x$ meets them all. And a sentence
without $c$ is proved with $c$ if and only if $T$ proves that it
follows from the existence of an $x$ that meets some finitely many
conditions. So an ideal element is safe when every finite part of its
conditions is met by something that the old calculus proves to exist,
and then it adds no theorem about the old objects. This is the
criterion of finite parts, proved here for derivations and without
models.

\begin{definition}[the infinite number]\label{def:nu}
The calculus with $\nu$ has the language of (S1) to (S4) with one more
constant, $\nu$. Its axioms are (S1) to (S4), with an instance of (S4)
for every formula of the enlarged language, and
\begin{enumerate}
\item[(N)] $\nu$ is a numeral;
\item[(N$_k$)] $k$ precedes $\nu$, one axiom for each numeral $k$ that
is written out.
\end{enumerate}
\end{definition}

The axioms (N$_k$) are a list that is given by a rule. In each of them
$k$ is a particular numeral, with its digits on the page. There is no
axiom in which $k$ is a variable: ``every numeral precedes $\nu$'' is
refuted, since $\nu$ is a numeral and does not precede itself. The same
distinction is made wherever ``for every numeral $k$'' is said of $\nu$
below: it means one proof for each written numeral, and not a proof of
the statement with a variable in the place of $k$. They are not a
table, and $\nu$ is not a row: it is an indeterminate of the sort of
numerals, in the sense of Section \ref{use}.

\begin{proposition}[what holds of $\nu$]\label{prop:nu}
Let $\varphi(x)$ be a formula in which $\nu$ does not occur. The
calculus with $\nu$ proves $\varphi(\nu)$ if and only if, for some
numeral $k$, (S1) to (S4) prove that $\varphi(x)$ holds of every
numeral $x$ that $k$ precedes. In particular a sentence without $\nu$
that is proved with $\nu$ is proved without it, and the calculus with
$\nu$ is consistent if (S1) to (S4) are.
\end{proposition}
\begin{proof}
By Theorem \ref{thm:ideal}, with (S1) to (S4) for $T$ and with three
kinds of condition on $\nu$: (N), the axioms (N$_k$), and the instances
of (S4) for formulas in which $\nu$ occurs. From right to left, put
$\nu$ for $x$. From left to right, the theorem gives finitely many
conditions such that (S1) to (S4) prove $\varphi(x)$ of every $x$ that
meets them. A condition of the third kind, with $x$ put for $\nu$, is
an instance of (S4) for a formula with the parameter $x$; it is proved
from (S1) to (S4) and may be dropped. Let $k$ be the greatest of the
numerals of the conditions (N$_j$) among the rest, or $0$ if there are
none. These conditions say that $j$ precedes $x$, for certain $j$ that
are $k$ or precede $k$; they follow from the assumption that $k$
precedes $x$, the order being transitive. So $\varphi(x)$ is proved of
every numeral $x$ that $k$ precedes. For the
last statement, let $\varphi$ be a sentence without $\nu$, falsity
included: if it is proved of every numeral that $k$ precedes, it is
proved, since $s(k)$ is such a numeral.
\end{proof}

What is proved of $\nu$ is what is proved of every sufficiently large
number. The schema of induction holds for all formulas in which $\nu$
occurs, so nothing need be transferred: the enlarged calculus has the
axioms of the old one, for more formulas. It is not complete. It proves
that $\nu$ is even or odd, and it proves neither that $\nu$ is even nor
that it is odd, since neither holds of all large numbers. To decide all
such questions at once is to choose an ultrafilter of the definable
sets of numerals, as in the definable ultrapower that
\citet[Section 6.2]{Hodges:1985} traces to Skolem. An ultrafilter is
not a string, and none is chosen here.

\emph{Infinitesimals.} The integers, rationals and reals of the
enlarged calculus are defined as in Sections \ref{intrat} and
\ref{reals}, by formulas in which $\nu$ may occur. The rational
$\delta=1/\nu$ is positive, and for each written numeral $k$ other than
$0$ it is proved that $\delta<1/k$: it is an infinitesimal, and it has
the inverse $\nu$. That $\delta<1/x$ for every numeral $x$ other than
$0$ is refuted, by $x=\nu$. A
number $t$ is \emph{finite} if for some numeral $k$ it is proved that
$|t|<k$. A real $r$ in whose rule $\nu$ does not occur is the
\emph{standard part} of $t$ if $|t-r|<2^{-k}$ is proved for every
numeral $k$. Let $t$ be $t(\nu)$ for a term $t(x)$ without $\nu$. By
Proposition \ref{prop:nu}, $r$ is the standard part of $t(\nu)$ exactly
when, for every $k$, it is proved without $\nu$ that $|t(x)-r|<2^{-k}$
for all large numerals $x$: when the sequence $t(x)$ is proved, bound
by bound, to tend to $r$. The derivative is computed as Robinson
computes it. For the square,
\[
\frac{(a+\delta)^2-a^2}{\delta}=2a+\delta ,
\]
and the standard part is $2a$. Not every finite number has a standard
part. It is proved that $(-1)^\nu$ is $1$ or $-1$, and neither equality
is proved, as with even and odd above. A standard part $r$ would
require, by Proposition \ref{prop:nu}, that $|(-1)^x-r|<1/2$ be proved
of all large numerals $x$; but $(-1)^x$ is $1$ at the even numerals and
$-1$ at the odd, and no real is within $1/2$ of both.

\emph{In Mathlib} the hyperreal numbers are the sequences of reals
taken up to an ultrafilter on the natural numbers that contains no
finite set, and such an ultrafilter is supplied by the axiom of choice.
The class of the sequence of the numbers themselves, there called
$\omega$, answers to $\nu$, and its inverse $\varepsilon$ to $\delta$.
Whatever holds of all large numbers holds of the classes, for this
ultrafilter and for any other without finite members, and the standard
part of a sequence that converges is its limit; both are checked in
\texttt{Bridge.lean}. By Proposition \ref{prop:nu}, then, what the
calculus with $\nu$ proves of $t(\nu)$ holds in the hyperreals of
Mathlib of the class of the sequence $t$. There every finite number has
a standard part, and that of $(-1)^\omega$ depends on the ultrafilter
that was chosen. The theorem of \L o\'s is in the library as well, for
ultraproducts of structures of first order.

\emph{Elementary steps.} Smooth analysis uses another infinitesimal: a
$d$ other than $0$ with $d^2=0$. One such is had with no new axiom, as
$\sqrt{2}$ was. The \emph{dual numbers} $a+bd$ are the tables
$\left(\begin{smallmatrix}a&b\\0&a\end{smallmatrix}\right)$, and for a
polynomial $f$ the table of $f(a+d)$ has $f(a)$ on the diagonal and
the derivative $f'(a)$ above it. The dual numbers are a ring and no
field, since $d$ has no inverse; $\delta$ has an inverse and its square
is not $0$. Smooth infinitesimal analysis asks that every function be
linear on the $d$ with $d^2=0$, in one way only, and this cannot be had together with
the law of the excluded middle \citep[Theorem 1.1]{Bell:2008}. The
Basel topos of \citet[Chapter VI]{Moerdijk:1991} is a model that has
both kinds of infinitesimal, with a logic that is not classical. It is
not developed here. Mathlib has the dual numbers; the copy examined has
no smooth infinitesimal analysis.

\section{Holors of numbers, blocks and volume}\label{tensors}

Section \ref{holors} had its indices and its values written out. With
the numbers at hand both restrictions can be lifted, and the things on
the page can be counted inside the calculus. This is stage II.

\begin{definition}[holors of a numerical shape]\label{def:tensor}
Let $E$ be a prefix-free table, the table of \emph{entries}. A
\emph{numerical shape} is a numeral other than $0$, or such a numeral
followed by a comma and a numerical shape. A holor over $E$ of the
shape $l$ is an $E$-string formed from $l$ rows. A holor of the shape
$l,s$ is a string formed from $l$ holors of the shape $s$. The number
of numerals in the shape is the \emph{dimension} of the holor.
\end{definition}

The indices of a dimension $l$ are the numerals that precede $l$. They
are given by a rule and are not rows of a table, so a sum over them is
a recursion, and the statements of Proposition \ref{prop:contract}
become theorems to be derived with (S4). The step is the successor $s$
kept below the bound: $j$ is the index after $i$ when $j=s(i)$ and $j$
precedes $l$. It is partial as before. Arithmetic on indices is now
available, and it is needed for shifting one holor against another;
the sum of two indices is an index only when it precedes the bound, and
a difference only when the second does not exceed the first. When the
entries are numbers they are not the rows of a table either (Remark
``where the theorem stops''). The entries are then set off by commas
and the levels by brackets, as pairs are in Section \ref{use}. The
integers and the rationals are tables of values in every respect but
that of being written out, and in them every value has a negative.

\emph{Blocks.} The holors over $E$ of one shape $s$ are finitely many,
and none is a beginning of another: by Lemma \ref{lem:rows}(3) two
$E$-strings of which one is a beginning of the other agree row by row,
and the longer is formed from more rows. Written out, they are a
prefix-free table $E_s$, and by Theorem \ref{thm:adjoin} its rows may
be taken for letters. A holor of the shape $l$ over $E_s$ is the same
string as a holor of the shape $l,s$ over $E$. A block structure is
thus one string cut at two levels, and part (3) of the theorem says
that nothing is lost by reading it at either. The levels may be
repeated, a block within a block, any number of times that is written
out.

Cutting at two levels is the least that a block structure does. Its use
is that the blocks which actually occur may be few among the strings of
their shape, and may be closed under the operations. The holor is then
a holor over the smaller table of those blocks, the description is
shorter, and the saving can be counted. Multilinear algebra is built
for the change of basis within a dimension; the grouping of indices
into blocks, and of blocks into kinds, it leaves to be done by hand.
The complex numbers are the example.

\begin{proposition}[the blocks of the complex numbers]\label{prop:blocks}
Let $K$ be a table of values in which every value has a negative, and
call a table of the form
$\left(\begin{smallmatrix}a&b\\-b&a\end{smallmatrix}\right)$ a
\emph{block}.
\begin{enumerate}
\item The sum and the product of two blocks are blocks, the product of
blocks is commutative, and the block with $a$ the zero and $b$ the unit
has the negative of the unit table for its square.
\item A block is the contraction of the row $a,b$ with one fixed holor
of three dimensions, each of two indices, whose entries are the zero,
the unit and the negative of the unit.
\item If $K$ has $q$ rows, the tables of $2n$ rows and $2n$ columns
that are made of $n^2$ blocks are $q^{2n^2}$ of the $q^{4n^2}$ tables
of that shape. Each is given by $2n^2$ values in place of $4n^2$.
\item The transpose of a block is the block with $-b$ for $b$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) The product of the blocks of $a,b$ and of $c,d$ is the block of
$ac-bd,\,ad+bc$, and this is unchanged when the two are exchanged. (2)
The fixed holor has for its two entries along the first dimension the
unit table and the table
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$; the
contraction multiplies the first by $a$, the second by $b$, and adds.
(3) A block is determined by $a$ and $b$, and a table of four values by
four. (4) By inspection.
\end{proof}

Over the reals the blocks are the complex numbers, $a+bi$ being the
block of $a,b$, and they add and multiply as the complex numbers do.
Among all tables of four reals they are a plane in a space of four
dimensions, and by (3) the like holds over a finite $K$: the tables
made of blocks are a part $q^{-2n^2}$ of all, which is small already
for the least $q$ and $n$. A table that is known to be made of blocks
is written with half the values, and the product of two such tables is
computed from the halves. The saving is $2n^2$ values, or $2n^2$ times
the length of a value in letters. By (2) the passage from the short
description to the long one is itself a contraction with a holor of
three dimensions. The rule of multiplication of the short descriptions
is another such holor: the product of $a,b$ and $c,d$ has at each place
a sum of products of an entry of the first, an entry of the second and
a fixed entry that is the zero, the unit or its negative.

Blocks of this kind have been found in a trained network.
\citet{Nanda:2023} train a small network to add modulo $113$ from
examples, and take the result apart. The network maps each of the two
numbers to the cosine and the sine of a few multiples of the
corresponding angle, forms the cosine and the sine of the sum by the
addition formulas, and reads the answer off; the map to its output is
approximately of rank ten, two for each of five frequencies (their
Sections 3 and 4). A cosine and a sine are the $a$ and the $b$ of a
block, and the addition formulas are the product of blocks of part (1).
The table of the sums modulo $113$, which the network at first stores
for the examples it was shown, is in the end replaced by five blocks,
and the correct answers on the examples not shown appear when the
stored part is removed (their Section 5). This is the phenomenon called
grokking, and on this reading it is the passage from a long description
to a short one that is closed under the operation. The gain is counted
in the example that follows.

\begin{example}[the gain for addition modulo $113$]\label{ex:gain}
The table of the sums modulo $113$ has $113^2=12769$ lines, each giving
one of $113$ values. Written in the two letters it takes $113^2$ times
the logarithm of $113$ to the base two, about $87{,}087$ letters. For a
residue $a$ and a frequency $k$ from $1$ to $56$, let the block of $a$
be the block of the cosine and the sine of the angle that is $ka$ parts
in $113$ of a full turn. By the addition formulas the product of the
blocks of $a$ and of $b$ is the block of $a+b$, and different residues
have different blocks. A single frequency therefore carries the whole
table: $c$ is the sum of $a$ and $b$ when the block of $c$ is the
product of their blocks.

A network keeps its values to a finite precision, and then the answer
is the $c$ whose blocks agree best with the products, the agreement
being added up over the frequencies that are kept (equation (1) of
Nanda et al.). Precisely: each cosine and sine is rounded; the product
of the rounded blocks of $a$ and $b$ is formed; its \emph{score} against
a candidate $c$ is the sum, over the frequencies, of the product of the
cosines plus the product of the sines, taken with the rounded block of
$c$; and an answer is right when $a+b$ has a better score than every
other candidate. The following was found by a program that runs through
all $12769$ pairs (\texttt{gain113.py}, forty lines, with exact
arithmetic after the rounding). With one frequency every answer is right when each
cosine and sine is rounded to a multiple of $2^{-10}$, and some are
wrong when it is rounded to a multiple of $2^{-9}$: for $214$ pairs a
wrong candidate has the better score. With the five
frequencies $14$, $35$, $41$, $42$, $52$ that Nanda et al.\ report for
their network, every answer is right when each cosine and sine is
rounded to a multiple of one half, so that it takes one of five values;
rounded to whole numbers, a wrong candidate is better for $120$ pairs
and as good as the right one for $1354$ more.

The blocks of the $113$ residues are thus $226$ values of $2049$
possibilities each with one frequency, about $2{,}486$ letters, or
$1130$ values of five possibilities each with five frequencies, about
$2{,}624$ letters. Either is about one thirty-fourth of the table.
These counts are of ideal packing, the logarithm of the number of
possibilities for each value. With every value written at a fixed width
the table takes seven letters for an entry, $89{,}383$ in all, and the
blocks $12$ letters for a value with one frequency, $2{,}712$ in all,
or $3$ letters with five frequencies, $3{,}390$ in all; the table is
then thirty-three or twenty-six times as long as the blocks. Five
coarse blocks do the work of one fine block at nearly the same cost,
which may be why a network that is pressed to keep its weights small
settles on several frequencies. A row of the table costs about $771$
letters for each residue, its blocks $22$ or $23$, and the residue itself
is $7$ letters. The rule ``add modulo $113$'' is shorter than any of
these, but it is a rule and not a table; the comparison made here is
between tables, in the manner of part (3).
\end{example}

By (4), permutation of dimensions and the passage to blocks do not
commute. To transpose a table of complex numbers leaves each number as
it was. To transpose the table of reals that is the same string
transposes each block as well, and takes each $a+bi$ to $a-bi$. The
question of Section \ref{intro}, whether a holor and the holor with its
dimensions permuted are one object, has thus one answer at the level of
the blocks and another at the level of their entries.

\emph{An open direction.} Sameness under permutation is left open here
on purpose. It is to be expected in the form of a grant that comes with
a kind of holor: a set of permutations of its dimensions, closed under
composition, under which a holor and its image count as one object. The
grant need not be all permutations. The relation ``sibling'' grants the
exchange of its two places and ``parent'' does not. The third network
of Example \ref{ex:networks}, three tables in a ring, has the same
value when the three are turned and in general another when their order
is reversed. And by (4) a grant made at one level of a block structure
is a different grant at another. What the grants are, how they combine
with grouping and with contraction, and whether a grading by dimension
survives them, are questions for further work. No statement of this
paper depends on an answer.

Subtraction was used, in the entry $-b$. Without it there are the
tables $\left(\begin{smallmatrix}a&b\\b&a\end{smallmatrix}\right)$,
which are closed under the sum and the product over every table of
values, the truth values and the chains included; their product is
commutative, and the square of the table with $a$ the zero and $b$ the
unit is the unit table, where for the blocks it was the negative of the
unit table. The formula for this product is checked in
\texttt{Bridge.lean} over any commutative semiring. Parts (1), (2) and
(4) of the proposition are checked there over the reals, and the count
of part (3) for $q=3$ and $n=1$.

\begin{definition}[size and volume]\label{def:volume}
A vertex of a network has as many \emph{legs} as it has dimensions. A
network is \emph{trivalent} if no vertex has more than three legs. Let
a network have $v$ vertices, $w$ wires and $e$ exterior dimensions. Its
\emph{size} is $v+e$ and its \emph{volume} is $v+w+e$. The volume of a
holor, for a given table of values and given index tables, is the least
volume of a trivalent network that has the holor for its value.
\end{definition}

The definitions are those of \citet[Section 2.1]{OpenAI:2026}, where
every index table is the table of the two letters and the values are a
field. Three is the least number of legs that will do. Vertices of two
legs are tables, and a network of tables is a row or a ring of them,
with the product or the sum of a diagonal for its value. With three
legs a wire can branch.

\begin{proposition}[size and volume]\label{prop:volume}
\begin{enumerate}
\item In a trivalent network the size is at most the volume, and the
volume is at most five halves of the size.
\item The volume of a product of two holors is at most the sum of
their volumes.
\item Let the index tables be the table of the two letters and let $K$
have $q$ rows, at least two. There are at most $V\cdot 4^{V}q^{8V}(3V+1)^{6V}$
trivalent networks of volume at most $V$ with different values, and
$q^{2^{u}}$ holors of $u$ dimensions. For every $u$ other than $0$,
therefore, some holor of $u$ dimensions has volume greater than
$2^{u}/20u$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Every wire takes up two legs and every exterior dimension one, and
there are at most $3v$ legs, so $2w+e\le 3v$. Hence
$v+w+e\le v+e+(3v-e)/2\le 5(v+e)/2$. (2) Write the two networks one
after the other. (3) A network of volume at most $V$ has at most $V$
vertices and at most $3V$ legs. The vertices have none to three legs
each, which can be so in at most $4^{V}$ ways; each has at most eight
entries, which gives at most $q^{8V}$ fillings; each leg is paired
with another or with none, in at most $(3V+1)^{3V}$ ways; and the
exterior dimensions are listed in at most $(3V+1)^{3V}$ orders. The
logarithm of the count to the base two is at most
$V(2+8\log_2 q+6\log_2(3V+1))+\log_2 V$. If $V\le 2^{u}/20u$ then
$\log_2(3V+1)\le u$ and $\log_2 V\le u$, so the bound is at most
$2^{u}\bigl((2+8\log_2 q)/20u+6/20\bigr)+u$, which is less than
$2^{u}\log_2 q$ when $u$ is at least $8$. For smaller $u$ the number
$2^{u}/20u$ is less than one, and every network has volume at least
one. The count of the descriptions and the inequality are checked in
the file \texttt{Volume.lean} (Section \ref{check}), the inequality in
the form that $V\cdot 4^{V}q^{8V}(3V+1)^{6V}<q^{2^{u}}$ whenever
$20uV\le 2^{u}$.
\end{proof}

\begin{example}[the holor of the product of tables]\label{ex:matmul}
Let $n$ be a power of two, with exponent $h$, and let the indices
below $n$ be written with $h$ bits. The holor $T_n$ has six dimensions
of $n$ indices, in three pairs, and its entry at $(i,j)$, $(j',k)$,
$(k',i')$ is the unit when $j=j'$, $k=k'$ and $i=i'$, and the zero
otherwise. Contracted with three tables it gives the sum of the
diagonal of their product, the third network of Example
\ref{ex:networks}. Written with bits it has $6h$ dimensions, and it is
the value of a network of $3h$ unit tables of two rows and no wire.
Its volume is therefore at most $9h$. The volume of $T_n$ grows as the
logarithm of $n$, although the product of two tables of $n$ rows has
$n^2$ entries, and the least number of multiplications that will form
it has long been studied and is settled by nothing that is used in
this paper.
\end{example}

Volume, then, measures a description and not a labor. By the count of
Proposition \ref{prop:volume}(3) a network of volume $V$ is written
with about $V\log V$ letters, and most
holors on $u$ bits have no network much shorter than the $2^{u}$ values
written out. A holor of small volume is one that has a short
description of this kind, as a table made of blocks has by Proposition
\ref{prop:blocks}. Part (2) bounds the volume of several holors taken
together by the sum of their volumes. Whether many copies of one holor,
on separate exterior dimensions, can have a volume much below that sum
is the question on which the argument of \citet{OpenAI:2026} turns: its
Theorem 2.1 derives such a saving from a supposed fast multiplication
of tables, and its Theorem 2.2 excludes the saving for a test of
whether the words of a list are distinct. Neither theorem is used here.

\emph{In Mathlib} matrices are the holors of two dimensions with any
finite sets for the indices, a matrix is formed from four blocks, and
the product of matrices is defined over any semiring. That the blocks
of Proposition \ref{prop:blocks} add and multiply as the complex
numbers of the library do, and that the map is one to one, is checked
in \texttt{Bridge.lean}.

\section{Future work}\label{future}

The three marks of Section \ref{use} will not be the only ones. A
formula that builds a set needs a colon or a bar, and the signs of
logic need marks of their own. A sign need not be one byte either. In
the convention of \TeX{} the name \verb*|\in | is one sign: it opens
with the backslash, \by{5C}, and closes with a space, \by{20}. Names
of this kind are within reach of Theorem \ref{thm:adjoin} as it stands.
Let each be written with the backslash in front and the space behind,
and let the space occur nowhere else in it. A table of such names is
prefix-free, since a row with another row for a beginning would have a
space elsewhere than at its end. Without the closing space this fails:
\verb|\in| is a beginning of \verb|\infty|. So a stock of signs that
is written out is adjoined as letters, however the signs are spelled.

The theorem stops where a rule begins. The names of variables and the
numerals are no finite stock. They are given by a rule, and are
constructed among the strings. To tell whether a string of bytes is
such a name is the work of a finite automaton. To cut a string of bytes
into signs and names is the work of a finite transducer, and this is
what the program \texttt{lex} produces from a description of the signs.
The theory of finite automata and transducers is therefore to be
developed from (S1) to (S4). Section \ref{rel} has the definitions. The
steps that remain are these.

\emph{Theorems.} Next come the classical theorems. An automaton can be
made deterministic. The sets accepted are closed under the Boolean
operations, concatenation and iteration. They are the sets denoted by
regular expressions, and each has a least deterministic automaton. The
states of the deterministic automaton are tables of states of the given
one, so the construction leads from a table to a table of tables and
stays among things written out. As long as an automaton is a table on
the page, a theorem about every automaton is a schema, as in Section
\ref{tables}. Once pairs are available an automaton is itself a string,
and the schema is to become one theorem.

\emph{Transducers.} The
correspondence $c$ of Theorem \ref{thm:adjoin} is the simplest
transducer, and the reading of a $T$-string back into letters is the
simplest lexer. A lexer in general takes the longest sign or name that
it can. To be proved of it: that it gives at most one output for each
string, and that writing its output out again gives back the string
that was read.

\emph{Machines.} A machine in the sense of \citet[Chapter
X]{Eilenberg:1974} is an automaton whose rows carry relations on a set
of data in place of letters, and a run composes them. Let the data be
strings and the relations be given by formulas. To put a letter $a$ on
a pushdown store is the relation $y=xa$ between the store before and
the store after, and to take it off is the converse. A parser of the
kind that the program \texttt{yacc} produces from a grammar is a
deterministic machine with such a store, and its table is written out.
To be proved of it, for the grammar given: that it accepts exactly the
strings that the grammar derives, and assigns to each a single
structural description.

With this the formulas of Section \ref{adjunction} are the strings that
such a parser accepts. In the file \texttt{Interp.thy} formulas and
derivations are objects of Isabelle/HOL; when they are strings,
Proposition \ref{prop:carry} can be stated in the theory of strings
itself. Libraries of automata exist for Lean and for Mizar. They are
built on types and on sets, whereas here an automaton is to be a table
and a run a string, with every theorem derived from (S1) to (S4). After
the formulas come Herbrand structures on finite holors.

\section{The machine check}\label{check}

The checks were made with Isabelle2025, in its object logics FOL and
HOL, and with Lean 4.34.1 without any library, all on one machine
without access to a network. There are sixteen files, and two more that
are of another kind and are described at the end of this section. All
eighteen are at \url{https://kornai.com/Cowork/2Ur}, with the commands
that check them.

\begin{center}
\small
\begin{tabular}{@{}llrl@{}}
\toprule
file & logic & lines & SHA-256, first sixteen digits\\
\midrule
\texttt{NearF.thy} & Isabelle/FOL & 702 & \texttt{218a3933bbeebb2a}\\
\texttt{TStrings.thy} & Isabelle/FOL & 1245 & \texttt{2eee3e2890b7ebb0}\\
\texttt{Records.thy} & Isabelle/FOL & 411 & \texttt{772e729949e75651}\\
\texttt{Tally.thy} & Isabelle/FOL & 459 & \texttt{b91c6b22b430659c}\\
\texttt{Peano.thy} & Isabelle/FOL & 794 & \texttt{67876c1eb551f829}\\
\texttt{Runs.thy} & Isabelle/FOL & 243 & \texttt{c597f12e2f4a792d}\\
\texttt{Transducers.thy} & Isabelle/FOL & 455 & \texttt{be7a0751c52eb76e}\\
\texttt{Interp.thy} & Isabelle/HOL & 763 & \texttt{d5a9097ea4573c23}\\
\texttt{Ideal.thy} & Isabelle/HOL & 435 & \texttt{a2107d5ccdc2c078}\\
\texttt{Rules.thy} & Isabelle/HOL & 153 & \texttt{7eab63769fa6101b}\\
\texttt{WithEmpty.thy} & Isabelle/FOL & 147 & \texttt{7124c57c443b9128}\\
\texttt{EmptyInterp.thy} & Isabelle/FOL & 379 & \texttt{6fdd8e5b84507bc0}\\
\texttt{NearF.lean} & Lean 4 & 997 & \texttt{fe47b7a36e5e1790}\\
\texttt{Written.lean} & Lean 4 & 122 & \texttt{e94230a7067f8d6d}\\
\texttt{Peano.lean} & Lean 4 & 294 & \texttt{72221bb002edd295}\\
\texttt{Holors.lean} & Lean 4 & 499 & \texttt{ca0cded72fe34d6b}\\
\bottomrule
\end{tabular}
\end{center}

\emph{Isabelle/FOL} is first-order logic with equality. The file
\texttt{NearF.thy} declares one sort of individuals, the constants $0$
and $1$, concatenation, and (S1) to (S4) as axioms, (S4) being a rule
with a variable for the property. A derivation in this file is
therefore a derivation in first-order logic from (S1) to (S3) and
instances of the schema (S4), and no set, number or function other than
concatenation is available in it. Derived there: Lemma
\ref{lem:strings}, all four parts; Lemma \ref{lem:rows}, all seven
parts, and Theorem \ref{thm:adjoin}(1), with any formula $T$ for ``is
a row'' and any formula $S$ for ``is a $T$-string'' of which the clause
of Proposition \ref{prop:clause}(1) is provable; that two such $S$ are
provably the same; and the first sentence of Lemma \ref{lem:bytes}. The file \texttt{TStrings.thy} contains the formula
of Definition \ref{def:table}, Proposition \ref{prop:frames}, and
Proposition \ref{prop:clause} for every formula $T$. Together they give
Lemma \ref{lem:rows} and Theorem \ref{thm:adjoin}(1) for every
prefix-free table with no assumption left, and for the table $B$ the
statement that the bytes satisfy (S1) to (S4) among the strings formed
from them.

The five further files in Isabelle/FOL import these two and state no
axiom. \texttt{Records.thy} proves the clause of a record for any first
entries and any step, under the assumption that good frames exist, the
induction being along the record. \texttt{Tally.thy} has the formula of
Definition \ref{def:tally} and Proposition \ref{prop:tally}(1).
\texttt{Peano.thy} has Proposition \ref{prop:tally}(2) and all five
parts of Proposition \ref{prop:peano}, part (4) with a variable for the
property. \texttt{Runs.thy} has Proposition \ref{prop:runs} and
\texttt{Transducers.thy} the clause of Definition
\ref{def:transducer}. In these two an automaton is given by formulas:
one for ``is a state'', the states being prefix-free; one for ``is a
transition'', which holds only between states; and a string of which
every state is a part, which for a table that is written out is the
states written one after the other. The table of letters is not used.

The files \texttt{WithEmpty.thy} and \texttt{EmptyInterp.thy} are for
the solution of Exercise \ref{ex:empty} (Appendix A), with induction a
schema. The first states the axioms (S0) to (S4$'$) and derives that
the strings other than $\varepsilon$ are closed under concatenation and
satisfy (S2), (S3) and every instance of (S4). The second works from
(S1) to (S4) and builds a copy of the extended calculus there: its
strings are $0$ and the strings $1x$, its empty string is $0$, its
letters are $10$ and $11$, and its concatenation takes $1x$ and $1y$ to
$1xy$. The copy is derived to satisfy (S0) to (S3$'$) and every instance
of (S4$'$). The concatenation of the copy is a relation that is proved
to have exactly one value; Isabelle/FOL has no description operator, so
the function symbol for it is assumed with its three equations.

\emph{Isabelle/HOL} is used for Proposition \ref{prop:carry} alone,
where formulas and derivations are themselves the objects reasoned
about and have to be defined by recursion. The file \texttt{Interp.thy}
defines terms, formulas, the eight rules, and the translation
$\varphi\mapsto\varphi^{*}$, and proves the proposition in both its
forms (\texttt{carry}, \texttt{carry\_open}). Variables are numbered
from the innermost quantifier outwards, so that the side condition on
the introduction of the universal quantifier becomes a shift of the
assumptions. The calculus is shown sound for the usual notion of a
model, hence consistent; its completeness is the classical theorem and
is not proved in the file. The file \texttt{Ideal.thy} imports it and
proves Theorem \ref{thm:ideal} (\texttt{ideal\_element}), with its three
steps as separate statements: \texttt{finite\_use},
\texttt{const\_var} and \texttt{gen\_const}.

\emph{Lean} covers what the others do not.
In \texttt{NearF.lean} the axioms are a class of models, with (S4)
taken for every property that Lean can express. Lemmas
\ref{lem:strings} and \ref{lem:rows} are proved again there, the
$T$-strings being defined by Lean's own recursion; so the Lean proof of
Lemma \ref{lem:rows} is a proof of the second-order statement, and it
is the Isabelle derivation that establishes the first-order one. Proved
in Lean only: Theorem \ref{thm:adjoin}(3), for the words over the
alphabet as a type with induction, with the correspondence $c$,
its being one-to-one and onto the $T$-strings, and the transport of
structures; the last clause of Lemma \ref{lem:bytes}; and the solution
of Exercise \ref{ex:empty}, in the form that the strings different from
$\varepsilon$ in a model of the extension are a model of (S1) to (S4),
and that a model of (S1) to (S4) with one new object is a model of the
extension. A model is exhibited for every alphabet.

The file \texttt{Written.lean} has a class of models with the axioms
(S1) to (S3) and without (S4), and proves Proposition
\ref{prop:written} in every such model: two closed terms, with any
bracketing, have the same value exactly when they have the same letters
in the same order. It depends on no axiom of Lean. The file
\texttt{Peano.lean} proves Proposition \ref{prop:peano} for lists of
the two letters, written with the last digit first. Its proofs are
written out by hand, with the differences between the letters and
between the empty and the nonempty lists proved by cases, because the
automation of Lean proves these by numbering. The audit at the end of
the file collects every constant on which each of the four theorems
depends, through statements, proofs, definitions and constructors. It
reports $57$, $66$, $46$ and $104$ constants, no axiom, and that the
type \texttt{Nat} is not among them; the types that do occur are those
of the two letters, of lists, of the logical connectives and of
equality. As a control the same audit reports \texttt{Nat} for a
statement about the length of a list and for the library's own proof
that the two letters differ. The guarantee is as good as the audit,
which is forty lines in the same file and can be read.

The file \texttt{Holors.lean} has the holors of Section \ref{holors} as
strings. The values are any type with a zero, a sum and a product that
satisfy the laws of Definition \ref{def:values} which the proofs use;
the indices are any type; an index table is a list of indices and a
shape a list of index tables. The same audit is run on the
definitions: the lists of indices of a shape, the holor with given
entries, the definition of a holor by recursion on the shape, the
entry read off a string, the product, the sum over an index table and
the contraction. It reports that none of them depends on \texttt{Nat}
or on an axiom. The proofs are written with the automation of Lean and
no such claim is made for them; they depend on the axioms of Lean for
propositional extensionality and quotients, and those about entries on
the axiom of choice as well, which the automation brings in for the
comparison of indices.

What is not checked by machine is the following. (a) Theorem
\ref{thm:adjoin}(2) is Proposition \ref{prop:carry} applied to
conditions (i) to (iii), which are derived in Isabelle/FOL, and so it
needs a derivation in Isabelle/FOL to be a derivation by the eight
rules. The rules of Isabelle/FOL for implication, the universal
quantifier, equality and reductio are among the eight. Its rules for
negation, conjunction, disjunction and the existential quantifier are
shown in the file \texttt{Rules.thy} to be derived rules of the eight,
when these connectives are defined in the usual way. The rewriting of
a derivation rule by rule is not formalized, since the derivations of
Isabelle are not objects of Isabelle. That the rows of different
letters are provably different is Proposition \ref{prop:written},
which is checked in Lean for every model of (S1) to (S3) and not as a
statement about derivations. (b) In the solution of
Exercise \ref{ex:empty} both halves are derived for formulas, in the
two files named above, the second half in the form of an interpretation
of the extended calculus in the old one, which gives consistency; the
construction is another than the one in the text. That
the extension proves nothing new about the strings other than
$\varepsilon$ is argued in the text from these, and is proved in Lean
for induction over all properties. (c) Proposition \ref{prop:nu} rests on Theorem \ref{thm:ideal}, which is
checked. Argued in the text: that an instance of (S4) with a variable
put for $\nu$ is an instance of (S4), and that the order of the
numerals is transitive; the order is not formalized. (d)
In Section \ref{rel} the definitions of relations, functions, monoids
and categories are not formalized, and the examples that follow them
are argued in the text. The formulas of regular expressions are
covered only through Proposition \ref{prop:clause}, which is proved for
any formula in the place of $T(y)$. That the relation of a transducer
with at most one transition for each state and letter is a partial
function is not derived. (e) In Sections \ref{holors} and \ref{tensors}, Proposition
\ref{prop:written} is checked for every model of (S1) to (S3), and the
holors of Definition \ref{def:holor} with their product and contraction
are checked as strings in \texttt{Holors.lean}, to the extent said
after Proposition \ref{prop:contract}. That check is in Lean, by
recursion and induction on lists; it is no derivation from (S1) to
(S4). Networks and their values are not formalized, nor are the holors
of a numerical shape (Definition \ref{def:tensor}). What is checked of
Propositions \ref{prop:blocks} and \ref{prop:volume} is checked of the
tables of the library, which are functions on finite sets of indices:
the four parts of the first over any commutative ring, with the two
counts of part (3), and part (1) of the second. For Proposition \ref{prop:volume}(3) the file \texttt{Volume.lean}
(120 lines, SHA-256 beginning \texttt{c41dd812ff132f39}, checked against Mathlib as
\texttt{Bridge.lean} is) counts what is written down to give a
trivalent network of volume at most $V$, proves the inequality for
every $u$ other than $0$ and every $q$ from two on, and concludes that,
however holors are assigned to what is written down, some holor of $u$
dimensions is assigned to nothing. That the value of a network is
determined by what is written down is the definition of a network and
is not formalized. The figures of Example \ref{ex:gain} were found by
program and are checked by no prover. The statements about the integers, the
rationals and the reals are not formalized. (f) The remarks, Sections
\ref{use} and \ref{future} and Example \ref{ex:sqrt2} state
intentions and standard facts.

Every file is accepted without error and without an open proof. The
Isabelle files assume nothing beyond their logic except (S1) to (S4).
Of the thirty statements of the Lean file whose dependencies were
printed, twenty-eight depend on no axiom; the two about structures use
one axiom of Lean, the soundness of quotients, through the
extensionality of functions, which enters with the fillings of
places. As a control, false variants of the
principal statements were added to copies of the Isabelle files, among
them Proposition \ref{prop:carry} without condition (iii), and each was
rejected. The principal statements are reproduced in Appendix B as
the checkers hold them. The files refer to the lemmas by their names
and to an earlier draft of this paper under the name \texttt{near-f}.

\emph{The library.} Of the two further files, \texttt{Bridge.lean} (466 lines,
SHA-256 beginning \texttt{0bbbaf8d74411cd7}), is checked with Lean
4.6.0-rc1 against Mathlib at its revision \texttt{55f0d234} of March
2024. Unlike the others it rests on all that the library rests on:
functions, sets, quotients and the axiom of choice. It derives nothing
from (S1) to (S4), and its logic is that of decision 9 of Section
\ref{intro}. The lists of the two letters satisfy the axioms (S0),
(S1), (S2$'$), (S3$'$) of Appendix A, and (S4$'$) for all
properties; this is proved in the file. The lists are therefore a model
of the calculus with the empty string, and whatever the calculus proves
is true of them. Inside this model the file compares the constructions
of the paper with declarations of the library. The comparison shows that
the definitions of the paper compute what those of the library compute.
It runs one way: no theorem of the library is carried back to the
calculus, and the definitions of the two sides are the same only where
the table below says that an agreement is proved.

Proved in the file are the following. Numerals: the successor of
Definition \ref{def:num}, computed on the list, takes the numeral of
$n$ to the numeral of $n+1$; the numerals of the definition are exactly
the numerals of numbers; and Proposition \ref{prop:peano}. Values: the
laws of Definition \ref{def:values} for the chain of seven values, by
running through all cases, that its unit has no negative, and its
partial difference with the twenty-eight lines. Steps:
that the last of five indices has no next, with examples of the
circular and the truncated conventions of the library. Contraction: the
two orders of Proposition \ref{prop:contract}(2) and the associativity
of the product of three tables, over any commutative semiring; part
(3) for a table; that three tables in a ring have the same value when
turned, with an example in which the reversed ring has another; the
associativity of the product of relations. The infinite number: what
holds of all large $n$ holds along every ultrafilter without finite
members, hence in the hyperreals of the library, for the order and for
any property of reals; and the standard part of a convergent sequence
is its limit. Elementary steps: the square of $a+d$ in the dual
numbers. Blocks: Proposition \ref{prop:blocks} over any commutative
ring, with the counts of part (3) for every finite ring and every $n$;
that the addition formulas of the cosine and the sine are the product
of blocks; and what is named after the proposition. Volume: the
inequalities of Proposition \ref{prop:volume}(1). The file is accepted
without error and without an open proof.

\begin{center}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
in this paper & in Mathlib & what is proved\\
\midrule
strings with $\varepsilon$ & \texttt{List Bool}, \texttt{FreeMonoid Bool} & lists are a model\\
(S3$'$) & \texttt{List.append\_eq\_append\_iff} & holds in the model\\
numerals, successor & \texttt{Nat}, \texttt{Nat.bits} & agreement, one to one\\
integers & \texttt{Int} & nothing; canonical forms in both\\
rationals & \texttt{Rat} & nothing; canonical forms in both\\
reals & \texttt{Real}, \texttt{CauSeq.Completion} & nothing; names for countably many\\
$\nu$, $\delta$ & \texttt{Hyperreal.omega}, \texttt{Hyperreal.epsilon} & large $n$ to classes, one way\\
standard part & \texttt{Hyperreal.st}, \texttt{Hyperreal.isSt\_of\_tendsto} & agrees on limits\\
transfer & \texttt{FirstOrder.Language.Ultraproduct.sentence\_realize} & nothing; the theorem of \L o\'s\\
dual numbers & \texttt{DualNumber}, \texttt{TrivSqZeroExt} & one example\\
tables of values & \texttt{CommSemiring} & the chain of seven\\
holors & \texttt{Holor} & nothing; shape a list of numbers\\
steps & \texttt{Fin}, subtraction in \texttt{Nat} & examples of three conventions\\
contraction & \texttt{Matrix.mul\_apply}, \texttt{Finset.sum\_comm} & the library's own statements\\
blocks & \texttt{Matrix}, \texttt{Matrix.fromBlocks} & agreement for the complex numbers\\
automata (Section \ref{rel}) & \texttt{DFA}, \texttt{NFA}, \texttt{RegularExpression} & nothing; on types and sets\\
\bottomrule
\end{tabular}
\end{center}

\section*{Contributions and acknowledgments}

The author is responsible for the whole. Much of the work was done with
an artificial-intelligence system, which the archive this version is
prepared for does not list among contributors, and so what was done by
whom is recorded here.

The problem and its terms are the author's: two urelements and
concatenation, without sets; strings that are not ordered sets of
instances; the bytes as a table that is constructed and not granted;
the statement that what is tabulated in full may be adjoined as
urelements without loss of generality, and that structures on the
larger alphabet are strongly equivalent to structures on the smaller;
the rule that nothing be left to an ``and so on''; the grading by
dimension and the renunciation of induction along the ordinals; the
ties to explicit finitism and to predicative arithmetic; the exercise
on the empty string; the plan of Section \ref{future}, with automata,
transducers and machines developed among the strings; the plan of
Sections \ref{nat} to \ref{nonstd}, with the natural numbers, the
integers, the reals standard and nonstandard, the infinitesimals of
Robinson developed and those of smooth analysis only noted, the
tensors, and the linking of all of it to the libraries of Lean; the
requirements of Sections \ref{holors} and \ref{tensors}, namely that
the values be a semiring or a ring and no field, with chains of a few
values in view and subtraction treated apart, that arithmetic on
indices is partial and the circular convention no general remedy, that
contraction be defined, that trivalent networks and their volume be
covered, and that a block structure be understood as a grouping with a
gain that is counted, the complex numbers among the tables of reals
being the example, and grokking read as such a gain; the partial
subtraction of a chain, and inhibition as a matter apart; the objection
that dimension does not order the objects, since shapes are permuted,
and the view that sameness under permutation is to be a grant, perhaps
of some permutations only, and an open direction; the order of exposition, with the
picture, the dependencies and the decisions first, and decisions 3 and
6 among them; that a comparison with the library has to say what it
rests on; and the aim of the whole.

Claude (Anthropic; the models Claude Fable 5 and Claude Fable 5.2)
worked with the author on this paper between 15 November and 11 December
2026. It chose the axioms (S1) to (S4) from the literature; gave the
definitions of table, prefix-free table and $T$-string, and the
definition of strong equivalence; stated and proved Lemmas
\ref{lem:strings} to \ref{lem:bytes} and the three propositions; gave
the theorem its three parts and their proofs; wrote the solution of the
exercise;
drafted the text; wrote the formal developments of Section
\ref{check}, ran them, and ran the controls. The formula of Definition
\ref{def:table} and Proposition \ref{prop:carry} were added on the
author's request that the recursion be written out and that the
carrying over of theorems be formalized. The example of $\sqrt{2}$
arose in conversation between the two. In Sections \ref{holors} to
\ref{tensors} the definitions, Propositions \ref{prop:written},
\ref{prop:contract}, \ref{prop:peano}, \ref{prop:nu},
\ref{prop:blocks} and \ref{prop:volume} with their proofs, Example
\ref{ex:gain}, Section \ref{rel} with its definitions and Proposition
\ref{prop:runs}, the formula of Definition \ref{def:tally},
Proposition \ref{prop:tally}, the five further files in Isabelle/FOL,
the two files for the exercise,
Theorem \ref{thm:ideal} with its proof and the file \texttt{Ideal.thy},
the file \texttt{Rules.thy},
the files \texttt{Written.lean} and \texttt{Peano.lean} with the audit,
the files \texttt{Holors.lean} and \texttt{Volume.lean}, the
comparison with Mathlib and the file \texttt{Bridge.lean} are Claude's,
as is the wording of Section \ref{intro} from ``The picture'' on; the
opening of that section is the author's. The author asked what
guarantees that Peano's axioms are proved without the numbers of Lean,
that the gain of Example \ref{ex:gain} be computed, that the formulas
for $I(t)$ and for transducers be written, that relations, functions,
monoids, categories, regular expressions, automata and transducers be
added, that holors be had as strings in the formal development, that
the lemma behind Proposition \ref{prop:nu} be stated as a theorem in
plain words, and that what was only argued be checked by machine. The
definitions of network,
size and volume follow \citet{OpenAI:2026}.

The author thanks Astra 6.2 (ChatGPT) for a review of the version of
11 December 2026. The review led to the following changes: the three
parts of Theorem \ref{thm:adjoin} are stated at their levels, part (3)
for words; tables and index tables are required to have a row, and the
holor of the empty shape is a value; Proposition \ref{prop:peano} is
described as a statement about the successor, with the strength of
Peano arithmetic credited to the literature and a missing clause of the
product supplied; the definition of the reals no longer promises a
computation; the passage on $(-1)^\nu$ is corrected and the written
numerals are told apart from variables; a network has named vertices;
the name of an algebraic number is no longer called canonical; the
score and the counts of Example \ref{ex:gain} are stated; and the plan
of Section \ref{intro} is shortened. The reviewer reran the Lean files
and matched the digests of Section \ref{check}.

\appendix
\section*{Appendix A: a solution of Exercise \ref{ex:empty}}
\addcontentsline{toc}{section}{Appendix A: a solution of Exercise \ref{ex:empty}}

\begin{proof}[Solution]
Add a constant $\varepsilon$ to the language and take the axioms
\begin{enumerate}
\item[(S0)] $\varepsilon x=x$ and $x\varepsilon=x$;
\item[(S1)] $(xy)z=x(yz)$;
\item[(S2$'$)] $\varepsilon$, $0$ and $1$ are pairwise distinct, and
none of them is of the form $xy$ with $x\neq\varepsilon$ and
$y\neq\varepsilon$;
\item[(S3$'$)] if $xy=uv$ then $x=uw$ and $wy=v$, or $xw=u$ and
$y=wv$, for some $w$;
\item[(S4$'$)] a property that holds of $\varepsilon$, and of $x0$ and
$x1$ whenever it holds of $x$, holds of every string.
\end{enumerate}
For an alphabet that is written out, (S2$'$) lists its letters with
$\varepsilon$ and (S4$'$) has a clause $xa$ for each letter $a$, as
before. The ideal element simplifies what it touches: the three cases
of (S3) have become two, the first case being either of the two at
$w=\varepsilon$, and the two base cases of (S4) have become one, the
letters being $\varepsilon0$ and $\varepsilon1$.

Cancellation is proved as in Lemma \ref{lem:strings}(1), with (S2$'$)
closing the side cases: if $ay=az$ then by (S3$'$) $a=aw$ and $wy=z$,
or $aw=a$ and $y=wz$; either way $w=\varepsilon$ by (S2$'$), and
$y=z$. From cancellation, $x=xy$ exactly when $y=\varepsilon$, since
$x\varepsilon=xy$ cancels to $\varepsilon=y$; so $\varepsilon$ is the
one string with $xx=x$. This equation mentions no letter, so it names
the same object over every alphabet, as $x+0=x$ names the same zero in
every ring; and it settles uniqueness, for if $e$ also satisfies (S0)
then $e=e\varepsilon=\varepsilon$. The correspondence of Theorem
\ref{thm:adjoin} extends by $\varepsilon\mapsto\varepsilon$, the
idempotent answering the idempotent.

Nothing is lost. By (S2$'$) the concatenation of two strings different
from $\varepsilon$ is not $\varepsilon$, so the strings different from
$\varepsilon$ are closed under concatenation; among them (S2) holds by
(S2$'$), (S3) holds with its first case restored as the instance
$w=\varepsilon$ of (S3$'$), and each instance of (S4) follows from
(S4$'$) applied to the property of being $\varepsilon$ or satisfying
the given one. Every theorem of the old calculus therefore stands,
read over the strings different from $\varepsilon$; this is
Proposition \ref{prop:carry}, with the letters unchanged and
$x\neq\varepsilon$ for $D(x)$. Nothing is gained
either, beyond the naming: the old strings together with one new
object, with concatenation extended by (S0), satisfy (S0) to (S4$'$),
each instance of (S4$'$) reducing, once $\varepsilon$ is removed from
terms by (S0) and each quantifier is split into its $\varepsilon$ case
and the rest, to an instance of (S4). So the extension is consistent
if the calculus of Definition \ref{def:strings} is, and this is the
method of ideal elements in miniature: the new object is justified by
consistency, and pays for itself in the simplifications.
\end{proof}

\citet[footnote 1]{Grzegorczyk:2008} remark that the theories of
concatenation with and without the empty word are interpretable in each
other, and they obtain a model with the empty word inside a model
without it by means of pairs. The solution above takes the other course
and adjoins the empty string as an ideal element. The axioms it arrives
at are close to the concatenation axioms of \citet{Corcoran:1974}, who
have the null string from the start, a predicate for the letters,
induction over all properties, and letters added at the front; (S3$'$)
is the axiom they call Tarski's law.

\emph{The empty holor.} Section \ref{holors} requires every index
table to have a row, because the calculus has no empty string. With
$\varepsilon$ adjoined the requirement can be dropped. A shape one of
whose index tables has no row then has exactly one holor,
$\varepsilon$, whatever its other dimensions are, and the vector with
no coordinates is $\varepsilon$. This is the convention of the file
\texttt{Holors.lean}, whose strings are lists, the empty list among
them, and its definitions go through unchanged. Two things are gained.
Statements about every shape lose an exception. And there is one case
with content: the product of a table of $m$ rows and no column with a
table of no row and $n$ columns is the table of $m$ rows and $n$
columns whose entries are all the zero, a sum over no index being the
zero; so a result that is not empty comes from factors that are. Spaces
of no dimension, the kernel of a one-to-one map among them, are had in
this way. One thing is not gained. The empty holor cannot be a letter:
$\varepsilon\varepsilon=\varepsilon$, and a string is not cut into
copies of $\varepsilon$ in one way. The statement that the holors of
one shape may be adjoined as letters therefore keeps its proviso that
no index table is empty. This paper does not take the course, since it
would have to run on the extended calculus throughout. It is left to
the continuation, which will need kernels.

\section*{Appendix B: the principal statements as checked}
\addcontentsline{toc}{section}{Appendix B: the principal statements as checked}

The statements are given in the notation of the files, with the logical
signs spelled in plain characters: \texttt{ALL}, \texttt{EX},
\texttt{\&}, \texttt{|}, \texttt{\~{}}, \texttt{-->}, \texttt{<->} for
the quantifiers and connectives of the logic checked in, \texttt{==>}
for ``from these, that'', and \texttt{!!} for ``for arbitrary''.
\texttt{cat(x,y)} is $xy$, and \texttt{a0}, \texttt{a1} are the
letters. In the second group \texttt{:} is membership, \texttt{<=} is
inclusion, \texttt{f ` G} is the set of the values of \texttt{f} on
\texttt{G}, and \texttt{\%n.\ t} is the function with the constant
value \texttt{t}.

\medskip\noindent From \texttt{NearF.thy} and \texttt{TStrings.thy}
(Isabelle/FOL):

{\small
\begin{verbatim}
S1:   cat(cat(x,y),z) = cat(x,cat(y,z))
S2:   a0 ~= a1        S2a0: a0 ~= cat(x,y)        S2a1: a1 ~= cat(x,y)
S3:   cat(x,y) = cat(u,v) ==>
        (x = u & y = v) | (EX w. x = cat(u,w) & cat(w,y) = v)
                        | (EX w. cat(x,w) = u & y = cat(w,v))
S4:   [| P(a0); P(a1); !!x. P(x) ==> P(cat(x,a0));
         !!x. P(x) ==> P(cat(x,a1)) |] ==> P(s)

beg(x,z)  <-> z = x | (EX y. z = cat(x,y))
endw(x,z) <-> z = x | (EX y. z = cat(y,x))
part(x,z) <-> z = x | (EX u. z = cat(u,x)) | (EX v. z = cat(x,v))
                    | (EX u v. z = cat(u,cat(x,v)))
seq(T,w,f,z) <->
    ~ part(f,z) & endw(cat(f,cat(z,f)),w) &
    (ALL b y. beg(b,w) & ~ part(f,y) -->
      (b = cat(f,cat(y,f)) --> T(y)) &
      (ALL u. b = cat(u,cat(f,cat(y,f))) -->
        (EX x t. ~ part(f,x) & T(t) & y = cat(x,t) & endw(cat(f,x),u))))
tstr(T,z) <-> (EX f w. seq(T,w,f,z))

tstr_clause:  tstr(T,z) <-> T(z) | (EX x t. tstr(T,x) & T(t) & z = cat(x,t))
tstr_unique:  (!!z. TS(z) <-> T(z) | (EX x t. TS(x) & T(t) & z = cat(x,t)))
                ==> TS(z) <-> tstr(T,z)

Assumed of T and TS in what follows:
  TS(z) <-> T(z) | (EX x t. TS(x) & T(t) & z = cat(x,t))
  [| T(t); T(s); beg(t,s) |] ==> t = s

adj_letter:   T(t) ==> TS(t)
adj_closed:   [| TS(x); TS(y) |] ==> TS(cat(x,y))
adj_S2:       [| T(r); TS(x); TS(y) |] ==> r ~= cat(x,y)
adj_S3:       [| TS(x); TS(y); TS(u); TS(v); cat(x,y) = cat(u,v) |] ==>
                (x = u & y = v)
                | (EX w. TS(w) & x = cat(u,w) & cat(w,y) = v)
                | (EX w. TS(w) & cat(x,w) = u & y = cat(w,v))
adj_S4:       [| TS(z); !!t. T(t) ==> phi(t);
                 !!x t. [| TS(x); T(t); phi(x) |] ==> phi(cat(x,t)) |]
                ==> phi(z)
\end{verbatim}
}

\noindent From \texttt{Ideal.thy} (Isabelle/HOL). \texttt{cf c k p} is
\texttt{p} with the variable \texttt{k} put for the constant
\texttt{c}; \texttt{gen c p} is \texttt{cf c 0 (subf shift p)}, so that
\texttt{All (gen c p)} says ``for every $x$, $p(x)$''; \texttt{csf q}
is the set of the constants of \texttt{q}; and \texttt{foldr Imp gs p}
is \texttt{p} with the formulas of the list \texttt{gs} in front of it
as hypotheses.

{\small
\begin{verbatim}
finite_use:  G |- p ==> EX F. finite F & F <= G & F |- p
const_var:   G |- p ==> cf c k ` G |- cf c k p
gen_const:   [| T |- p; !!q. q : T ==> c ~: csf q |] ==> T |- All (gen c p)
inst_gen:    subf (inst (Con c)) (gen c p) = p
ideal_element:
  (!!q. q : T ==> c ~: csf q) ==>
  (T Un Gamma |- p) =
  (EX gs. set gs <= Gamma & T |- All (gen c (foldr Imp gs p)))
\end{verbatim}
}

\noindent From \texttt{Records.thy}, \texttt{Tally.thy} and
\texttt{Peano.thy} (Isabelle/FOL); \texttt{B} and \texttt{St} are any
formulas, and \texttt{ones(m)} is \texttt{\~{} part(a0,m)}:

{\small
\begin{verbatim}
rcd(B,St,w,f,z) <->
    ~ part(f,z) & endw(cat(f,cat(z,f)),w) &
    (ALL b y. beg(b,w) & ~ part(f,y) -->
      (b = cat(f,cat(y,f)) --> B(y)) &
      (ALL u. b = cat(u,cat(f,cat(y,f))) -->
        (EX x. ~ part(f,x) & St(x,y) & endw(cat(f,x),u))))
gen(B,St,z) <-> (EX f w. rcd(B,St,w,f,z))

gen_clause:  [| !!f x z. [| St(x,z); G(f,z) |] ==> G(f,x);
                !!f z. G(f,z) ==> ~ part(f,z);
                !!z. EX f. unb(f) & G(f,z) |]
             ==> gen(B,St,z) <-> B(z) | (EX x. gen(B,St,x) & St(x,z))

tb(y)   <-> y = cat(a1,cat(a0,a1))
ts(x,y) <-> (EX c r. ones(r) & x = cat(c,cat(a0,r)) &
              (y = cat(cat(c,a0),cat(a0,cat(r,r))) |
               y = cat(cat(c,a1),cat(a0,cat(cat(r,r),a1)))))
num(x,t) <-> ones(t) & gen(tb,ts,cat(x,cat(a0,t)))

num_clause:  num(x,t) <-> (x = a1 & t = a1) |
               (EX c r. num(c,r) & ((x = cat(c,a0) & t = cat(r,r)) |
                                    (x = cat(c,a1) & t = cat(cat(r,r),a1))))

b1(x)      <-> x = a1 | (EX y. x = cat(a1,y))
numeral(x) <-> x = a0 | b1(x)
sc(x,y)    <-> (x = a0 & y = a1) | (EX t. num(x,t) & num(y,cat(t,a1)))

num_total:    b1(x) ==> EX t. num(x,t)
num_fun:      [| num(x,t); num(x,t') |] ==> t = t'
num_inj:      [| num(x,t); num(y,t) |] ==> x = y
num_onto:     ones(t) ==> EX x. num(x,t)
sc_total:     numeral(x) ==> EX y. numeral(y) & sc(x,y)
sc_fun:       [| sc(x,y); sc(x,y') |] ==> y = y'
sc_inj:       [| sc(x,y); sc(x',y) |] ==> x = x'
sc_not0:      sc(x,a0) ==> False
peano_induct: [| P(a0); !!x y. [| numeral(x); P(x); sc(x,y) |] ==> P(y) |]
              ==> numeral(x) --> P(x)
sc_0: sc(a0,a1)                sc_1: sc(a1,cat(a1,a0))
sc_x0: b1(x) ==> sc(cat(x,a0),cat(x,a1))
sc_x1: [| b1(x); sc(x,y) |] ==> sc(cat(x,a1),cat(y,a0))
\end{verbatim}
}

\noindent From \texttt{Runs.thy} and \texttt{Transducers.thy}
(Isabelle/FOL). Assumed of \texttt{Qs}, \texttt{Tr}, \texttt{ini} and
\texttt{Bd}: that \texttt{Qs} is prefix-free, that a transition is
between strings of which \texttt{Qs} holds, and that every such string
is a part of \texttt{Bd}.

{\small
\begin{verbatim}
rb(y)   <-> (EX a q. Tr(ini,a,q) & y = cat(q,a))
rs(d,e) <-> (EX p a q x. Tr(p,a,q) & d = cat(p,x) & e = cat(q,cat(x,a)))
leads(z,q) <-> Qs(q) & gen(rb,rs,cat(q,z))

leads_clause:  leads(z,q) <-> Tr(ini,z,q) |
                 (EX x a p. leads(x,p) & Tr(p,a,q) & z = cat(x,a))

xb(g,y)   <-> (EX a v q. Tr(ini,a,v,q) & y = cat(q,cat(a,cat(g,v))))
xs(g,d,e) <-> (EX p a v q x r. Tr(p,a,v,q) & unb(g) &
                ~ part(g,x) & ~ part(g,r) & d = cat(p,cat(x,cat(g,r))) &
                e = cat(q,cat(cat(x,a),cat(g,cat(r,v)))))
tk(g,z,v,q) <-> Qs(q) & unb(g) & ~ part(g,z) & ~ part(g,v) &
                gen(xb(g),xs(g),cat(q,cat(z,cat(g,v))))
taken(z,v,q) <-> (EX g. tk(g,z,v,q))

taken_clause:  taken(z,v,q) <-> Tr(ini,z,v,q) |
                 (EX x a r u p. taken(x,r,p) & Tr(p,a,u,q) &
                                z = cat(x,a) & v = cat(r,u))
\end{verbatim}
}

\noindent From \texttt{Interp.thy} (Isabelle/HOL), where \texttt{G |- p}
says that the formula \texttt{p} is derivable from the set \texttt{G}:

{\small
\begin{verbatim}
datatype 'c tm = Var nat | Con 'c | Cat "'c tm" "'c tm"
datatype 'c fm = Eq "'c tm" "'c tm" | Fls | Imp "'c fm" "'c fm" | All "'c fm"

Assm:  p : G ==> G |- p
ImpI:  insert p G |- q ==> G |- Imp p q
ImpE:  [| G |- Imp p q; G |- p |] ==> G |- q
Raa:   insert (Imp p Fls) G |- Fls ==> G |- p
AllI:  subf shift ` G |- p ==> G |- All p
AllE:  G |- All p ==> G |- subf (inst t) p
Refl:  G |- Eq t t
Repl:  [| G |- Eq t u; G |- subf (inst t) p |] ==> G |- subf (inst u) p

trt (Var n) = Var n                  trf (Eq t u) = Eq (trt t) (trt u)
trt (Con a) = r a                    trf Fls = Fls
trt (Cat t u) = Cat (trt t) (trt u)  trf (Imp p q) = Imp (trf p) (trf q)
                                     trf (All p) = All (Imp D (trf p))
Dat t = subf (%n. t) D
CL = All (All (Imp (Dat (Var 1))
                   (Imp (Dat (Var 0)) (Dat (Cat (Var 1) (Var 0))))))

Assumed of r and D:  fvt (r a) = {}  and  fvf D <= {0}

carry:  [| A |- p;  fvf p = {};
           !!q. q : A ==> B |- trf q;
           !!a. B |- Dat (r a);
           B |- CL;
           !!q. q : B ==> fvf q = {} |]
        ==> B |- trf p

sound:       [| G |- p; !!q. q : G ==> sat I J e q |] ==> sat I J e p
consistent:  ~ ({} |- Fls)
\end{verbatim}
}


\begin{thebibliography}{99}

\bibitem[Bell(2008)]{Bell:2008}
Bell, John~L. (2008).
\newblock \emph{A primer of infinitesimal analysis}, 2nd edition.
\newblock Cambridge University Press.

\bibitem[Chomsky(1965)]{Chomsky:1965}
Chomsky, Noam (1965).
\newblock \emph{Aspects of the theory of syntax}.
\newblock MIT Press.

\bibitem[Corcoran et~al.(1974)Corcoran, Frank, and Maloney]{Corcoran:1974}
Corcoran, John, William Frank, and Michael Maloney (1974).
\newblock String theory.
\newblock \emph{Journal of Symbolic Logic} 39(4), 625--637.

\bibitem[Domingos(2025)]{Domingos:2025}
Domingos, Pedro (2025).
\newblock Tensor logic: the language of {AI}.
\newblock arXiv:2510.12269.

\bibitem[Eilenberg(1974)]{Eilenberg:1974}
Eilenberg, Samuel (1974).
\newblock \emph{Automata, languages, and machines}, volume A.
\newblock Academic Press.

\bibitem[Enderton(2001)]{Enderton:2001}
Enderton, Herbert~B. (2001).
\newblock \emph{A mathematical introduction to logic}, 2nd edition.
\newblock Harcourt/Academic Press.

\bibitem[Ganea(2009)]{Ganea:2009}
Ganea, Mihai (2009).
\newblock Arithmetic on semigroups.
\newblock \emph{Journal of Symbolic Logic} 74(1), 265--278.

\bibitem[Grzegorczyk(2005)]{Grzegorczyk:2005}
Grzegorczyk, Andrzej (2005).
\newblock Undecidability without arithmetization.
\newblock \emph{Studia Logica} 79(2), 163--230.

\bibitem[Grzegorczyk and Zdanowski(2008)]{Grzegorczyk:2008}
Grzegorczyk, Andrzej, and Konrad Zdanowski (2008).
\newblock Undecidability and concatenation.
\newblock In A.~Ehrenfeucht, V.~W. Marek, and M.~Srebrny, editors,
\emph{Andrzej Mostowski and foundational studies}, 72--91. IOS Press.
\newblock Seen in the authors' manuscript of 12 April 2007.

\bibitem[Herbrand(1930)]{Herbrand:1930}
Herbrand, Jacques (1930).
\newblock \emph{Recherches sur la th\'eorie de la d\'emonstration}.
\newblock Thesis, Paris.
\newblock Chapter 5 seen in the English translation, Investigations in
proof theory: the properties of true propositions, in
\citet{vanHeijenoort:1967}, 525--581.

\bibitem[Hilbert(1926)]{Hilbert:1926}
Hilbert, David (1926).
\newblock {\"U}ber das {U}nendliche.
\newblock \emph{Mathematische Annalen} 95, 161--190.
\newblock Seen in the English translation, On the infinite, in
\citet{vanHeijenoort:1967}, 367--392.

\bibitem[Hodges(1985)]{Hodges:1985}
Hodges, Wilfrid (1985).
\newblock \emph{Building models by games}.
\newblock Cambridge University Press.

\bibitem[Kornai(2003)]{Kornai:2003b}
Kornai, Andr\'as (2003).
\newblock Explicit finitism.
\newblock \emph{International Journal of Theoretical Physics} 42(2),
301--307.

\bibitem[Kornai(2023)]{Kornai:2022}
Kornai, Andr\'as (2023).
\newblock \emph{Vector semantics}.
\newblock Springer.

\bibitem[Kornai(2025)]{Kornai:2025}
Kornai, Andr\'as (2025).
\newblock Cluster automata.
\newblock arXiv:2503.22000.

\bibitem[Moerdijk and Reyes(1991)]{Moerdijk:1991}
Moerdijk, Ieke, and Gonzalo~E. Reyes (1991).
\newblock \emph{Models for smooth infinitesimal analysis}.
\newblock Springer.

\bibitem[Nanda et~al.(2023)Nanda, Chan, Lieberum, Smith, and Steinhardt]{Nanda:2023}
Nanda, Neel, Lawrence Chan, Tom Lieberum, Jess Smith, and Jacob
Steinhardt (2023).
\newblock Progress measures for grokking via mechanistic
interpretability.
\newblock arXiv:2301.05217.
\newblock Sections 1 to 5 seen.

\bibitem[Nelson(1986)]{Nelson:1986}
Nelson, Edward (1986).
\newblock \emph{Predicative arithmetic}.
\newblock Princeton University Press.

\bibitem[OpenAI(2026)]{OpenAI:2026}
OpenAI (2026).
\newblock The matrix multiplication exponent is nine fourths.
\newblock OpenAI Math Release preprint, edition of 24 November 2026.
\newblock Sections 1 and 2 and the proof of Lemma 27.1 seen; the rest
has not been read.

\bibitem[Quine(1936)]{Quine:1936}
Quine, Willard Van~Orman (1936).
\newblock Definition of substitution.
\newblock \emph{Bulletin of the American Mathematical Society} 42(8),
561--569.
\newblock Seen as reprinted in \citet{Quine:1995}, 61--69.

\bibitem[Quine(1946)]{Quine:1946}
Quine, Willard Van~Orman (1946).
\newblock Concatenation as a basis for arithmetic.
\newblock \emph{Journal of Symbolic Logic} 11(4), 105--114.
\newblock Seen as reprinted in \citet{Quine:1995}, 70--82.

\bibitem[Quine(1995)]{Quine:1995}
Quine, Willard Van~Orman (1995).
\newblock \emph{Selected logic papers}, enlarged edition.
\newblock Harvard University Press.

\bibitem[Robinson(1966)]{Robinson:1966}
Robinson, Abraham (1966).
\newblock \emph{Non-standard analysis}.
\newblock North-Holland.

\bibitem[{\v S}vejdar(2009)]{Svejdar:2009}
{\v S}vejdar, V{\'\i}t{\v e}zslav (2009).
\newblock On interpretability in the theory of concatenation.
\newblock \emph{Notre Dame Journal of Formal Logic} 50(1), 87--95.
\newblock Seen in the author's version of 10 December 2007.

\bibitem[Tarski(1951)]{Tarski:1951}
Tarski, Alfred (1951).
\newblock \emph{A decision method for elementary algebra and geometry},
2nd edition.
\newblock University of California Press.
\newblock Seen in the printing of the RAND Corporation, report R-109
(revised May 1951; second edition 1957).

\bibitem[Tarski(1956)]{Tarski:1956}
Tarski, Alfred (1956).
\newblock The concept of truth in formalized languages.
\newblock In \emph{Logic, semantics, metamathematics}, 152--278.
Clarendon Press.
\newblock English version, made from the German of 1936, of a paper
that appeared in Polish in 1933.

\bibitem[van Heijenoort(1967)]{vanHeijenoort:1967}
van Heijenoort, Jean, editor (1967).
\newblock \emph{From Frege to G\"odel: a source book in mathematical
logic, 1879--1931}.
\newblock Harvard University Press.

\bibitem[Visser(2009)]{Visser:2009}
Visser, Albert (2009).
\newblock Growing commas. {A} study of sequentiality and concatenation.
\newblock \emph{Notre Dame Journal of Formal Logic} 50(1), 61--85.

\end{thebibliography}
\end{document}